\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage{booktabs,array}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{HTML}{173E62}
\definecolor{teal}{HTML}{006D67}
\definecolor{rust}{HTML}{B44524}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\newcommand{\authorGajjala}{Rishikesh Gajjala}
\newcommand{\authorKhan}{Arindam Khan}
\newcommand{\authorRaman}{Rajiv Raman}
\newcommand{\authorRay}{Saurabh Ray}
\newcommand{\paperauthor}{\authorGajjala, \authorKhan, \authorRaman, \authorRay}
\hypersetup{pdftitle={A (2 + epsilon)-approximation for weighted rectangle packing and a linear bound for coloring rectangles},
  pdfauthor={\paperauthor},
  pdfsubject={Maximum weight independent set, the clique LP, and the chromatic number of rectangle intersection graphs},
  pdfkeywords={rectangle intersection graphs, linear programming, independent sets, graph coloring, guillotine cuts}}
\newcommand{\A}{\mathcal A}
\newcommand{\ls}{\log^*}
\newcommand{\digits}{d}
\newcommand{\T}{\mathcal T}

\newcommand{\LP}{\mathrm{LP}}

\newcommand{\arr}[1]{\xrightarrow{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\gopt}{\OPT_{\mathrm{g}}}
\newcommand{\HH}{{\Pi_y}}
\newcommand{\VV}{{\Pi_x}}
\newcommand{\F}{\mathcal F}

\newcommand{\PP}{\mathcal P}
\newcommand{\R}{\mathcal R}
\newcommand{\OO}{\mathcal O}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\eps}{\varepsilon}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\setlist{leftmargin=*,topsep=5pt,itemsep=3pt,parsep=0pt}
\newcounter{procedure}
\newenvironment{procedure}[1]{%
  \par\addvspace{.8\baselineskip}\noindent
  \begin{minipage}{\linewidth}\small
  \refstepcounter{procedure}%
  {\color{ink}\hrule height .65pt}\vspace{5pt}
  \noindent{\color{ink}\bfseries Algorithm~\theprocedure.\quad #1}\par
  \vspace{3pt}\setlength{\parskip}{2pt}\setlength{\parindent}{0pt}%
  \setlist[enumerate]{leftmargin=1.7em,label=\arabic*.,itemsep=2pt,parsep=0pt,topsep=3pt}
}{\par\vspace{4pt}{\color{ink}\hrule height .45pt}\end{minipage}%
  \par\addvspace{.8\baselineskip}}
\newcommand{\paperpart}[2]{%
  \clearpage\pdfbookmark[0]{Part #1. #2}{part.#1}%
  \noindent{\color{ink}\large\bfseries Part #1\quad #2\par}%
  \vspace{.45em}{\color{ink}\hrule height .65pt}\nobreak
}
\begin{document}
\begin{center}
{\LARGE\bfseries A \(\boldsymbol{(2+\eps)}\)-approximation for weighted rectangle packing\\[.18em]
and a linear bound for coloring rectangles\par}
\vspace{1.1em}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}cccc@{}}
  {\large\authorGajjala} & {\large\authorKhan} & {\large\authorRaman} & {\large\authorRay} \\[.3em]
  Pramaana Labs & IISc & IIIT-Delhi & NYU Abu Dhabi
\end{tabular*}
\end{center}

\begin{abstract}
For every fixed \(\eps>0\), we give a deterministic polynomial-time \((2+\eps)\)-approximation for maximum weight independent set of \(n\) axis-parallel rectangles in the plane. This improves the previous \(O(\log\log n)\) bound for arbitrary weights and matches the best known ratio for unit weights. We show that the ordinary guillotine dynamic program has worst-case ratio \(\Theta(1+\ls n)\). Our algorithm allows the program to keep several rectangles in a box and reserve space between them for lighter rectangles.

Given a family of axis-parallel rectangles in the plane with clique number \(\omega\), we find a proper coloring with \(O(\omega)\) colors in deterministic polynomial time. This improves the \(O(\omega\log\omega)\) bound of Chalermsook and Walczak. We also prove that the integrality gap of the standard clique LP for weighted rectangle packing is bounded by an absolute constant.
\end{abstract}

\section{Introduction}\label{sec:intro}

An instance of \emph{maximum weight independent set of rectangles} (MWISR) consists of a family \(\R\) of \(n\) axis-parallel rectangles in the plane, each with a nonnegative weight \(w_R\). A \emph{packing} is a pairwise disjoint subfamily. We seek a packing \(\F\) of maximum weight \(w(\F)=\sum_{R\in\F}w_R\). Write \(\OPT\) for this maximum.

\begin{theorem}\label{th:goal}
For every fixed \(\eps>0\), there is a deterministic polynomial-time \((2+\eps)\)-approximation algorithm for MWISR.
\end{theorem}

Our second main result concerns coloring. The intersection graph of \(\R\) has one vertex per rectangle and an edge for every intersecting pair. Its chromatic number \(\chi(G)\) is the minimum number of packings into which we can partition \(\R\). Write \(\omega(G)\) for its clique number.

\begin{theorem}[Coloring]\label{thm:chi}
Given a family of axis-parallel rectangles in the plane with intersection graph \(G\), we can find a proper coloring of \(G\) with \(O(\omega(G))\) colors in deterministic polynomial time.
\end{theorem}

Asplund and Gr\"unbaum~\cite{ag} proved a quadratic bound in 1960. Chalermsook and Walczak~\cite{cw} improved it to \(O(\omega\log\omega)\) for \(\omega\ge2\). Theorem~\ref{thm:chi} gives the best possible dependence up to an absolute constant, since a clique needs a different color for each vertex.

The geometric lemma behind Theorem~\ref{thm:chi} also gives a second packing algorithm. It rounds the standard clique LP~\eqref{eq:lp}, whose optimum we denote by \(\LP\).

\begin{theorem}[Clique LP]\label{thm:main}
There is an absolute constant \(K\) such that a deterministic polynomial-time algorithm finds a packing of weight at least \(\LP/K\) on every instance of MWISR. In particular, \(\LP\le K\OPT\).
\end{theorem}

For every \(\delta>0\), Ajwani, Gajjala, Raman and Ray~\cite[Theorem~1.1]{agrr} and Bal~\cite[Theorem~3]{bal} give examples with \(\LP/\OPT\ge5/2-\delta\). Hence no algorithm can guarantee \(\LP/(2+\eps)\) for \(\eps<1/2\). Theorem~\ref{th:goal} compares the output directly with \(\OPT\).

\paragraph{Previous work on packing.}

Agarwal, van Kreveld and Suri~\cite{aks} divided the input at a median vertical line and recursed on either side. Weighted interval scheduling on the rectangles meeting the line extends their \(O(\log n)\)-approximation to arbitrary weights. We use a covering version of this construction in Section~\ref{sec:points}. Chan and Har-Peled~\cite{chp} improved the ratio to \(O(\log n/\log\log n)\), and Chalermsook and Walczak~\cite{cw} obtained \(O(\log\log n)\). Adamaszek and Wiese~\cite{aw} gave a quasi-polynomial-time approximation scheme. A polynomial-time constant-factor approximation for arbitrary weights remained open~\cite{cw,cpw}.

For unit weights, Mitchell~\cite{mitchell} gave the first constant-factor approximation, and G\'alvez et al.~\cite{galvez} obtained \(2+\eps\) for every fixed \(\eps>0\). Gajjala, Raman and Ray~\cite[Sections~5--6]{grr} obtained the same ratio using guillotine cuts, including when the ratio of positive weights is bounded by a fixed constant~\cite[Theorem~22]{grr}. Theorem~\ref{th:goal} removes this restriction and matches the best known unweighted ratio.

\subsection{The clique LP and coloring}\label{sec:lp}

The variable \(x_R\) specifies the fraction of rectangle \(R\) selected. Each point has capacity one, so the relaxation is
\begin{equation}\label{eq:lp}
  \LP=\max\left\{\sum_{R\in\R}w_R x_R :
       x\ge 0,\quad \sum_{R\ni p}x_R\le 1
                 \quad\text{for every }p\in\mathbb R^2\right\}.
\end{equation}
A pairwise intersecting family of rectangles has a common point, by the interval Helly property on each axis. Hence~\eqref{eq:lp} is the clique-constrained LP for the intersection graph.

For unit weights, Zerbib~\cite[Theorems~1 and~2]{zerbib} proved that \(O(\OPT)\) points suffice to meet all rectangles and that \(n\) rectangles of maximum depth \(\omega\) contain a packing of size \(\Omega(n/\omega)\). Here the \emph{depth} at a point is the number of rectangles containing it. The maximum depth equals the clique number.

Theorem~\ref{thm:main} extends the packing bound to arbitrary weights. Indeed, \(x_R=1/\omega\) for every \(R\) is feasible, so \(\LP\ge w(\R)/\omega\). The algorithm therefore finds a packing of weight \(\Omega(w(\R)/\omega)\). By LP duality this bound implies \(\chi_f(G)=O(\omega)\) for fractional coloring (Corollary~\ref{cor:color}). Theorem~\ref{thm:chi} gives the same dependence for ordinary coloring.

\paragraph{One interval per rectangle.}
Imagine giving each rectangle \(R\) an interval \(I_R\) of possible colors. Two rectangles need attention only if they intersect and their intervals overlap. Our main geometric lemma lets us charge each such pair to one of its members, with at most \(O(|I_R|)\) charges per rectangle \(R\). There is one exception. A rectangle may contain many disjoint rectangles whose intervals are strictly inside its own.

We use the labels and marks of Zerbib~\cite{zerbib}, based on work of Chalermsook and Walczak~\cite{cw}. If too many earlier rectangles would charge \(R\), we give \(R\) a longer interval. We choose its position according to the direction from which the charges come. Then, if \(R\) charges \(T\) for a proper crossing, the earlier rectangles responsible for the change also meet \(T\). This lets us bound the number of such charges to \(T\).

\paragraph{Two ways to handle containment.}
For the LP, we replace each rectangle by a number of copies proportional to its fractional value, up to rounding. We try one color at a time. A copy with \(s\) available colors receives a value proportional to \(1/s\) on each of them. The charge bound controls how much weight we lose to intersecting pairs. For the exceptional pairs, optimality of the LP bounds the weight that can be packed inside the outer rectangle.

For coloring, we give each slot a constant number of colors. We try these colors one at a time for rectangles with long intervals. For short intervals we split the rectangles between the two children of a node until each rectangle reaches a slot. Both procedures may postpone a rectangle, but only if many rectangles containing it receive colors from its interval. This ensures that one round halves the maximum depth of the uncolored family.

\subsection{The guillotine dynamic program}\label{sec:guilldp}

A \emph{guillotine cut} divides a box horizontally or vertically from one side to the opposite side. A packing is \emph{guillotine separable} if such cuts recursively isolate its rectangles, each assigned intact to one child at every split. Cuts may follow sides. Let \(\gopt\) be the maximum weight of such a packing. The ordinary dynamic program~\cite{abed} computes \(\gopt\) on inputs with distinct side coordinates (Section~\ref{sec:color}). Write \(\ls n\) for the number of applications of \(\log_2\) needed to reduce \(n\) to at most one.

\begin{theorem}[Guillotine cuts]\label{thm:color}
The worst-case ratio \(\OPT/\gopt\) on \(n\) rectangles is \(\Theta(1+\ls n)\), even for unit weights. In the upper bound, \(n\) can be replaced by the size \(s\) of an optimal packing. In fact, any \(s\ge1\) rectangles of positive area with pairwise disjoint interiors can be partitioned into \(O(1+\ls s)\) guillotine-separable classes. This number of classes is tight up to a constant factor.
\end{theorem}

For unit weights, Gajjala, Raman and Ray~\cite[Theorem~13]{grr} proved that a packing of size \(s\) has a guillotine-separable subfamily of size \(\Omega(s/(1+\ls s))\), and that this is tight. With arbitrary weights such a subfamily may have negligible weight. We instead partition the packing into guillotine-separable classes before seeing the weights. A heaviest class then gives the upper bound of Theorem~\ref{thm:color}.

Section~\ref{sec:color} groups rectangles into rows, each crossed by a common horizontal line. If each row has at most \(k\) members, a constant number of colors leaves only \(O(\log^2(k+2))\) uncolored members in each row. Iterating this bound gives the iterated logarithm.

\subsection{Modifying the dynamic program}

A box at which the ordinary program stops contributes at most one rectangle. For unit weights one can instead stop with a packing of polylogarithmic size~\cite{grr}. With arbitrary weights, a single rectangle may be worth as much as all the others together. We would like to keep that rectangle while continuing to search the space around it.

\paragraph{1. Price the space left for lighter rectangles.}
Group the rectangles by weight and compute the table from light to heavy. A choice in a box can include both rectangles of the current group and disjoint subboxes reserved for lighter rectangles. The price of a reserved box is the value already computed for it. If a comparison packing satisfying the local conditions has current weight \(a>0\) and total price \(p\), Lemma~\ref{le:price} gives a table value of at least \(p+(1-2\alpha)a\), where \(\alpha>0\) depends only on \(\eps\). Because \(p\) enters in full, each retained rectangle incurs the factor \(1-2\alpha\) only once.

\paragraph{2. Follow one optimal packing through two orders of cuts.}
Following~\cite[Lemmas~19 and~21]{grr}, we cut the enclosing box in two ways. The partition \(\HH\) favors vertical cuts meeting little weight and uses horizontal cuts between them. The partition \(\VV\) exchanges the axes. We construct the partitions independently and compare them only in the analysis.

A rectangle removed by a horizontal cut in \(\HH\) and a vertical cut in \(\VV\) contains their intersection. Counting intersections alone gives no bound on the lost weight. Instead, we group the rejected vertical lines into runs, each spanned by a rectangle of the packing (Lemma~\ref{le:windows}). We do the same for the rejected horizontal lines. Away from the ends of the runs and the gaps between them, a double loss would force two spanning rectangles to intersect. Lemma~\ref{le:double} bounds the remaining losses.

\paragraph{3. Choose current rectangles and reserved boxes together.}
We put weights on points so that every rectangle contains at least its own weight. We obtain these points by covering intervals on median vertical lines. In a box of small point weight they determine a small grid. Rounding the coordinates of a current rectangle or a reserved box to this grid gives a \emph{block}. Many actual placements may give the same block. The local packing theorem (Theorem~\ref{th:local}) uses solutions in enclosed regions to choose a short list of placements for the surrounding blocks. The list is short enough that a quasi-polynomial search on it takes polynomial time in \(n\).

We try several ways of grouping the weights. In the trial chosen in Section~\ref{sec:bands}, let \(S_{\HH}\) and \(S_{\VV}\) be the rectangles retained by the two partitions. Lemma~\ref{le:union} gives \(w(S_{\HH})+w(S_{\VV})\ge(1-3\alpha)\OPT\). Since each table recovers at least a \(1-2\alpha\) fraction of its retained weight, the better output has weight at least
\[
 (1-2\alpha)\max\{w(S_{\HH}),w(S_{\VV})\}
 \ \ge\ \tfrac12(1-2\alpha)(1-3\alpha)\OPT
 \ \ge\ \frac{\OPT}{2+\eps},
\]
where we choose \(\alpha<\min\{1/20,\eps/(10(2+\eps))\}\).

\subsection{Conventions and guide to the proofs}\label{sec:rank}

\paragraph{Intersections and coordinates.}
Call the lower endpoint of a projection its \emph{start} and the upper one its \emph{end}. For closed rectangles any shared point is a conflict. We allow repeated rectangles, points and segments. On each axis, sort endpoints with starts before ends at ties, break remaining ties by input order and replace endpoints by their ranks. If only intersections of interiors count as conflicts, assume positive area and put ends before starts at ties.

Either ranking gives positive-area rectangles with distinct side coordinates and the original intersection graph. On this grid the open and closed conventions give the same graph and the same clique LP. Ranking takes \(O(n\log n)\) comparisons of input coordinates. For the bit complexity we take the weights to be rationals in binary. For packing we discard zero weights. We handle empty instances directly. Ratios of optima refer to instances with \(\OPT>0\).

\paragraph{Guide to the proofs.}
The three parts are independent. In Part~I we use the interval lemma twice before proving it. In Part~II we use the local packing theorem in the same way. In Part~III the input is already a packing. Each color class there must admit a sequence of guillotine cuts.

\begin{center}
\small
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}ll l@{}}
\toprule
Result & Main step & Proof\\
\midrule
Theorem~\ref{thm:main} & Rounding the clique LP & Sections~\ref{sec:lists} and~\ref{sec:round}\\
Theorem~\ref{thm:chi} & Coloring rectangles & Sections~\ref{sec:lists} and~\ref{sec:trees}\\
Lemma~\ref{lem:input} & Assigning intervals & Sections~\ref{sec:geometry} and~\ref{sec:assign}\\
\addlinespace
Theorem~\ref{th:goal} & Modified dynamic program & Sections~\ref{sec:local}--\ref{sec:account}\\
Theorem~\ref{th:local} & Local packing & Sections~\ref{sec:prsep}--\ref{sec:runs}\\
\addlinespace
Theorem~\ref{thm:color} & Guillotine colorings & Section~\ref{sec:color}\\
\bottomrule
\end{tabular*}
\end{center}

\paperpart{I}{Rounding the clique LP and coloring rectangles}

\section{One interval for each rectangle}\label{sec:lists}

In a grid of disjoint horizontal strips crossed by disjoint vertical strips, the depth is two, yet every strip can have arbitrarily many neighbors. We could give the horizontal strips one color and the vertical strips another. We would like to use this idea even when a rectangle plays the role of a horizontal strip in one crossing and a vertical strip in another.

Let \(\F\) be a finite family of closed rectangles of depth at most \(N\), where \(N\ge1\) is a power of four. We allow repetitions. Take two disjoint copies of \([0,32N)\), one for each sign \(+\) and \(-\). Bisect each interval repeatedly down to unit intervals, which we call \emph{slots}. We obtain two binary trees with \(64N\) slots in all. Any two nodes in these trees are disjoint or one contains the other. Write \(|J|\) for the length of a node \(J\), equivalently its number of slots.

\begin{lemma}[Interval assignment]\label{lem:input}
We can assign a node \(I_R\) to each \(R\in\F\) with the following properties for absolute constants \(C,A\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:depth} For every node \(J\), the rectangles with \(I_R\subseteq J\) have depth at most \(C|J|\).
\item\label{it:charge} Consider every intersecting pair \(S,T\) with \(I_S\cap I_T\ne\varnothing\). Call the pair \emph{exceptional} if
\[
             T\subseteq S\quad\text{and}\quad I_T\subsetneq I_S,
\]
or if the reverse holds. We can charge every other such pair to one of its members so that each \(R\) receives at most \(A|I_R|\) charges.
\end{enumerate}
The assignment and the charges can be found in time polynomial in \(|\F|\) and \(\log(2N)\).
\end{lemma}

The distinction between the two containments matters. When \(T\subseteq S\) but \(I_T=I_S\), we must charge the pair. When \(I_T\subsetneq I_S\), many disjoint rectangles \(T\) inside \(S\) could use the same small interval. Part~\ref{it:depth} bounds their depth even in this case.

We first give the two applications of Lemma~\ref{lem:input}. Its proof in Sections~\ref{sec:geometry} and~\ref{sec:assign} is independent of both applications.

\section{Rounding the clique LP}\label{sec:round}

We give each rectangle a number of copies proportional to its LP value, up to rounding. The role of the weights is particularly simple for copies contained in another copy.

\subsection{Copies and containments}\label{sec:exchange}

Take an optimal solution \(x\) of~\eqref{eq:lp} for the closed ranked input. Let \(N\) be the least power of four at least \(2n\). Make \(m_R=\lfloor Nx_R\rfloor\) copies of \(R\), each with weight \(w_R\). The resulting family \(\F\) has depth at most \(N\). Since each \(w_R\le\LP\), its total weight \(U\) satisfies
\begin{equation}\label{eq:copies}
  U=\sum_{R\in\R}m_Rw_R
       \ \ge\ N\LP-\sum_{R\in\R}w_R
       \ \ge\ \tfrac12 N\LP .
\end{equation}

\begin{lemma}[Containments]\label{lem:replacement}
Let \(S\in\F\). If a subfamily \(\T\) of copies contained in \(S\) has depth at most \(h\), then \(w(\T)\le h w_S\).
\end{lemma}
\begin{proof}
Assume \(\T\) is nonempty. Give each of its copies value \(1/h\) and add the values of copies of the same original. This gives a feasible fractional packing \(y\) supported inside \(S\). Let \(R\) be the original of \(S\). In \(x\), remove the entire value \(x_R>0\) of \(R\) and add \(x_Ry\). At every point of \(S\) we add at most what we removed, and elsewhere nothing changes. Optimality of \(x\) gives \(w(\T)/h\le w_R=w_S\).
\end{proof}

\subsection{Trying one slot at a time}

Apply Lemma~\ref{lem:input} to \(\F\). From here on \(R,S,T\) denote individual copies. Put \(s_R=|I_R|\) and choose an integer \(H\ge A+C\). For each slot \(t\) define
\[
 z_R(t)=
 \begin{cases}
   1/(2Hs_R) & \text{if } t\subseteq I_R,\\
   0 & \text{otherwise.}
 \end{cases}
\]
Thus every copy gets the same total value \(1/(2H)\) over all slots. To measure how much we can keep, use the score
\begin{equation}\label{eq:score}
 F(z)=\sum_{R\in\F} w_R z_R
           -\sum_{\{S,T\}\in E}\min\{w_S,w_T\}\,z_Sz_T ,
\end{equation}
where \(E\) consists of the unordered pairs of distinct intersecting copies. For a zero-one vector this is a lower bound on the weight we can keep. Indeed, whenever two selected copies intersect, delete a lighter one. Each deletion uses a different term of the second sum.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Sum the score over the \(64N\) slots. The first sum contributes \(U/(2H)\). A pair with disjoint intervals contributes no penalty. For each remaining pair, the shorter interval lies in the longer one. The total penalty of the pair over all slots is therefore
\begin{equation}\label{eq:paircost}
    \min\{w_S,w_T\}\sum_t z_S(t)z_T(t)
       = \frac{\min\{w_S,w_T\}}{4H^2\max\{s_S,s_T\}} .
\end{equation}

\emph{Charged pairs.}
Each pair charged to \(R\) costs at most \(w_R/(4H^2s_R)\). Lemma~\ref{lem:input}\ref{it:charge} allows at most \(As_R\) such pairs, for a total of at most \(Aw_R/(4H^2)\).

\emph{Exceptional pairs.}
Fix the outer copy \(S\). The inner copies \(T\) have \(I_T\subsetneq I_S\), so their depth is at most \(Cs_S\) by Lemma~\ref{lem:input}\ref{it:depth}. They all lie inside \(S\). By Lemma~\ref{lem:replacement}, their total weight is at most \(Cs_Sw_S\). Summing~\eqref{eq:paircost} over them gives at most \(Cw_S/(4H^2)\).

Consequently,
\[
  \sum_t F(z(t))\ \ge\ \frac{U}{2H}-\frac{(A+C)U}{4H^2}
                           \ \ge\ \frac{U}{4H}.
\]
Choose a slot with maximum score. By~\eqref{eq:copies} its score is at least \(\LP/(512H)\). Fix the coordinates of \(z\) one at a time, each time taking the better of zero and one. The score is affine in each coordinate separately, so it never decreases. Delete conflicts as above and return the corresponding originals. Two copies of the same rectangle intersect, so the returned packing has the same weight as the surviving copies. This proves the bound with \(K=512H\).

\emph{Running time.}
It suffices to impose the constraints of~\eqref{eq:lp} at the \(O(n^2)\) pairs of left and bottom coordinates. Indeed, any nonempty set of rectangles covering a point also covers the lower left corner of their common intersection. We can solve this rational LP in polynomial time. As \(N<8n\), there are \(O(n^2)\) copies and \(O(n)\) slots. After the interval assignment, even recomputing the score at each choice takes polynomial time. We use a fixed integer \(H\) and powers of two for \(s_R\). Thus all products in~\eqref{eq:score} have polynomial bit length, and their sums do as well. Use input order, extended by copy number, and a fixed order of slots to break ties.
\end{proof}

\subsection{Fractional coloring}

The fractional chromatic number \(\chi_f(G)\) is the minimum total nonnegative weight on independent sets such that the sets containing each vertex have total weight at least one. The following standard implication~\cite{cv} explains what LP rounding alone gives for coloring.

\begin{corollary}\label{cor:color}
Every rectangle intersection graph \(G\) satisfies \(\chi_f(G)\le K\omega(G)\), with \(K\) as in Theorem~\ref{thm:main}.
\end{corollary}
\begin{proof}
Assume \(G\) is nonempty. The dual of fractional coloring maximizes \(\sum_R w_R\) over nonnegative weights for which every packing has weight at most one. For such weights, \(x_R=1/\omega(G)\) is feasible in~\eqref{eq:lp}. Thus
\[
      \frac{\sum_R w_R}{\omega(G)}\le\LP\le K\OPT\le K .
\]
Maximizing over the dual weights proves the claim.
\end{proof}

\section{Coloring the intersection graph}\label{sec:trees}

We give each slot a constant number of colors. A rectangle may use any color in its interval. We work in rounds, each of which colors enough rectangles to halve the maximum depth of the uncolored family.

\subsection{What one round must do}\label{sec:roundcolor}

Let \(n\) be the number of rectangles in the current nonempty family and let \(\omega\) be its maximum depth. Apply Lemma~\ref{lem:input} with \(N\) the least power of four at least \(\omega\). Put \(s_R=|I_R|\) and fix integers \(B\ge 2C\) and \(D\ge\max\{2,A+B\}\). We will color a subfamily properly, giving each colored \(R\) a color from a slot in \(I_R\). We require the following guarantee.
\begin{quote}
For every postponed \(T\), at least \(Bs_T\) distinct rectangles containing \(T\) receive colors from slots in \(I_T\) in this round.
\end{quote}

This suffices to halve the depth. Fix a point \(p\). Let \(\mathcal J\) consist of the inclusion-maximal intervals of postponed rectangles through \(p\). Each \(J\in\mathcal J\) accounts for at least \(B|J|\) colored rectangles through \(p\). They are distinct across nodes because the nodes are disjoint and each colored rectangle uses just one slot. Thus \(\sum_{J\in\mathcal J}B|J|\le\omega\). By Lemma~\ref{lem:input}\ref{it:depth}, the number of postponed rectangles through \(p\) is at most
\[
         \sum_{J\in\mathcal J}C|J|\le (C/B)\omega\le\omega/2.
\]

Call \(I_R\) \emph{long} if \(s_R>\log_2 n\) and \emph{short} otherwise. We use disjoint colors for the two groups and ignore pairs between them. A long interval gives us enough chances to try one color at a time. For short intervals we can afford a splitting algorithm whose running time is exponential in the interval length.

\subsection{Long intervals}\label{sec:long}

Process the slots in any fixed order. At each slot, try \(4D\) fresh colors in succession. For a given color the candidates are the uncolored rectangles whose intervals are long and contain the slot. Orient their intersection graph. On a charged pair, direct the edge \emph{toward} the rectangle that received the charge. On an exceptional pair, direct it from the outer rectangle to the inner one, as specified in Lemma~\ref{lem:input}.

Give each rectangle in this group an auxiliary weight, initially one. For each color we find an independent set of candidates that \emph{dominates} at least half the candidate weight. A rectangle is dominated if it is selected or receives an edge from a selected rectangle.

We recall the greedy proof of Harutyunyan, Le, Newman and Thomass\'e~\cite[Lemmas~2.1--2.2]{hlnt}. Select a vertex whose out-neighbors have at least as much weight as its in-neighbors. Such a vertex exists because, after multiplying each comparison by the weight of the vertex itself and summing, each arc contributes the same product on both sides. Remove the selected vertex and all its neighbors from this search and repeat. At least half the weight removed at each step is dominated, and the selected vertices are independent.

Give the selected rectangles the current color and retire them. Among the remaining candidates, halve the weight of each dominated rectangle and multiply the weight of each other rectangle by \(3/2\). Leave all other weights unchanged. Since at least half the candidate weight is dominated, the total weight never increases. In particular, no weight exceeds \(n\).

Postpone the rectangles still uncolored after all the trials. Each such \(T\) was a candidate for \(4Ds_T\) colors. If it was dominated fewer than \(Ds_T\) times, its final weight would exceed
\[
       (1/2)^{Ds_T}(3/2)^{3Ds_T}
       =(27/16)^{Ds_T}>2^{s_T}>n,
\]
where \(D\ge2\). Each domination comes from a different colored rectangle, since a rectangle retires when colored. At most \(As_T\) of them can use pairs charged to \(T\). Thus at least \((D-A)s_T\ge Bs_T\) distinct containers received colors from \(I_T\). All weights are dyadic rationals of \(O(N)\) bits, since there are \(O(N)\) colors.

\subsection{Splitting a graph with vertex costs}\label{sec:split}

For short intervals we send rectangles down the trees. A rectangle may already have been charged for an intersection with a rectangle that will join us only in the left child. We can forget this charge if we go right. This gives each vertex two costs, one for each child.

For a finite simple graph \(G=(V,E)\), let \(e(X)\) count the edges inside \(X\). Grzesik, Kopfov\'a, Kucheriya, Li and Prorok~\cite{mad} proved that if every nonempty subgraph has average degree less than \(2q\), we can partition the vertices so that within each part every nonempty subgraph has average degree less than \(q\). We adapt their weighting argument to include costs. An additive \(D\) in the bound for each child will let us control the running time.

\begin{lemma}\label{lem:split}
Let \(k,D\) be positive integers. Give each vertex \(v\) two nonnegative integer costs \(b_0(v),b_1(v)\), and put \(b=b_0+b_1\). Suppose
\begin{equation}\label{eq:mad}
          e(X)+\sum_{v\in X} b(v)\le Dk|X|
                      \qquad(X\subseteq V).
\end{equation}
In time \(2^{O(k)}\poly(|V|,\log(2D))\) we can partition \(V=V_0\mathbin{\dot\cup}V_1\) so that
\begin{equation}\label{eq:halved}
          e(X)+\sum_{v\in X} b_i(v)\le D(k/2+1)|X|
                      \qquad(i=0,1,\ X\subseteq V_i).
\end{equation}
\end{lemma}

\begin{proof}
Return two empty parts if \(V\) is empty. Otherwise we find a nonempty set \(T\) to partition \emph{last}. Vertices in \(T\) pay in full for edges to \(V\setminus T\) and share the cost of edges within \(T\). We choose \(T\) so that the weights defining these shares stay in a bounded range. This will bound the number of moves in a local search on \(T\).

\paragraph{Finding \(T\).}
Start with \(p_v=1\) for all vertices. For \(p_v>0\) define
\[
           L_v=b(v)+\sum_{u\sim v}\frac{p_v}{p_v+p_u}.
\]
A neighbor with \(p_u=0\) contributes one. Lowering \(p_v\) reduces the share paid by \(v\) on each edge to a positive-weight neighbor.

Set \(\eta=1/(2k+1)\) and \(M=2k(2k+1)\). As long as some vertex has \(p_v>0\) and \(L_v>D(k+1)\), multiply its weight by \(1-\eta\). Immediately after the \(M\)-th multiplication at a vertex, reset its weight to zero. When the process stops, take \(T=\{v:p_v>0\}\).

Suppose \(T\) is empty. Every vertex then had \(M\) updates. We bound the total contribution of each edge \(uv\) to the loads at these updates. By \(\ln x\le x-1\), a multiplication at \(v\) decreases \(\ln(p_u+p_v)\) by
\[
             -\ln\left(1-\eta\frac{p_v}{p_u+p_v}\right)
              \ \ge\ \eta\frac{p_v}{p_u+p_v},
\]
and likewise at \(u\). Sum these decreases up to and including the last multiplication at either endpoint, stopping \emph{before} the last reset to zero. The sum \(p_u+p_v\) starts at two and ends at \((1-\eta)^M\). The earlier reset only decreases it. Thus the edge contributes at most
\[
      \ln 2+M\ln\left(1+\frac{1}{2k}\right)
       \ \le\ 1+\frac{M}{2k}=2k+2
\]
to the sum, over all updates, of \(\eta\) times the load of the updated vertex.

Every update uses a load greater than \(D(k+1)\). Each vertex contributes its fixed cost \(M\) times. Since \(M\eta=2k\), summing and applying~\eqref{eq:mad} to \(V\) gives
\[
  2kD(k+1)|V|
     < 2k\sum_{v\in V}b(v)+(2k+2)e(V)
     \le (2k+2)Dk|V|.
\]
The two ends are equal, a contradiction. Hence \(T\) is nonempty.

\paragraph{Extending a partition.}
Recursively partition \(V\setminus T\) with the original costs. The hypothesis is inherited by every induced subgraph. Let \(U_i\) be the part sent to side \(i\). For \(v\in T\) put \(c_i(v)=b_i(v)+|N_G(v)\cap U_i|\). For an assignment \(f:T\to\{0,1\}\), the load of \(v\) on side \(i\) is
\[
       L_i(v)=c_i(v)+
       \sum_{\substack{u\in T,\ u\sim v\\f(u)=i}}\frac{p_v}{p_v+p_u}.
\]
Then \(L_0(v)+L_1(v)=L_v\le D(k+1)\). Start with all of \(T\) on one side. Whenever \(L_{f(v)}(v)>D(k/2+1)\), move \(v\) to the other side. Its load drops by more than \(D\), so the potential
\[
   \sum_{v\in T}\frac{c_{f(v)}(v)}{p_v}
       +\sum_{\substack{uv\in E(G[T])\\ f(u)=f(v)}}\frac{1}{p_u+p_v}
\]
drops by more than \(D/p_v\ge D\). Indeed, only terms involving \(v\) change, and these sum to its load divided by \(p_v\).

At termination put \(V_i=U_i\cup f^{-1}(i)\). For \(X\subseteq V_i\), use the recursive bound on \(X\cap U_i\) and add the loads of \(X\cap T\). Each edge inside \(X\cap T\) contributes one in total. Edges from \(X\cap T\) to \(X\cap U_i\) are counted in the costs \(c_i\). This proves~\eqref{eq:halved}.

\paragraph{Running time.}
Each call makes at most \(M|V|\) weight updates. For every \(v\in T\) we have \(1/p_v\le (1-\eta)^{-M}\le e^{2k+1}\) and \(c_i(v)\le L_v\le D(k+1)\). The potential is nonnegative, so the number of moves is bounded by its initial value divided by \(D\), at most
\[
             e^{2k+1}\bigl((k+1)|V|+|E|/D\bigr).
\]
There are at most \(|V|\) nonempty calls. The positive weights are powers of \(2k/(2k+1)\) with exponents at most \(M\). Thus each load is a sum of at most \(|V|\) rationals, each with \(O(k^2\log(2k)+\log(2D))\) bits. We can compare loads exactly in polynomial time. The logarithms are used only in the analysis.
\end{proof}

\subsection{Short intervals}\label{sec:short}

We now restrict the family and all charges to rectangles with short intervals. Process the two trees from the roots down. A rectangle \(R\) starts at \(I_R\). We either postpone it when it starts or send it down a single path to a slot.

\paragraph{The invariant.}
At node \(J\), let \(P\) be the rectangles sent there by its parent. For \(R\in P\), let \(b_J(R)\) count pairs charged to \(R\) whose other member \(T\) has \(I_T\subseteq J\), including equality. We maintain
\begin{equation}\label{eq:inv}
        e(X)+\sum_{R\in X} b_J(R)\le D(|J|+2)|X|
              \qquad(X\subseteq P).
\end{equation}
Here \(e(X)\) counts all intersections within \(X\), including containments. At a root \(P\) is empty. The extra \(2D\) per rectangle allows us to pay the additive \(D\) in Lemma~\ref{lem:split} at every level.

\paragraph{Adding new rectangles.}
For each \(T\) starting at \(J\), postpone it if at least \(B|J|\) members of \(P\) contain it. Each of these containers will receive a color from a slot in \(J\), giving the required guarantee for \(T\). Add the other new rectangles to \(P\) to form \(P'\). For \(R\in P'\) define \(b'_J(R)\) as before, now counting only charges with \(I_T\subsetneq J\).

For \(X\subseteq P'\), put \(Y=X\cap P\). We claim
\begin{equation}\label{eq:enter}
 e(X)+\sum_{R\in X} b'_J(R)
 \ \le\ e(Y)+\sum_{R\in Y} b_J(R)+(A+B)|J||X\setminus Y|.
\end{equation}
Consider an edge of \(X\) with at least one new endpoint. If it was charged to an old endpoint, it was included in that endpoint's cost and now drops out of the cost. Edges charged to a new endpoint, together with its costs for smaller intervals, use at most \(A|J|\) per new rectangle. Every exceptional edge with a new endpoint joins it to an old rectangle containing it, since old rectangles started at strict ancestors of \(J\). The test allows at most \(B|J|\) such edges per new rectangle. This proves~\eqref{eq:enter}. Applying~\eqref{eq:inv} to \(Y\) and using \(A+B\le D\) gives~\eqref{eq:inv} for \(P'\) with costs \(b'_J\).

\paragraph{Passing to the children.}
If \(J\) has children \(J_0,J_1\), then \(b'_J(R)=b_{J_0}(R)+b_{J_1}(R)\). Evaluate both costs for every \(R\in P'\) before deciding where it goes (Figure~\ref{fig:costs}). Apply Lemma~\ref{lem:split} to the intersection graph of \(P'\) with these two costs and \(k=|J|+2\). Send part \(i\) to \(J_i\). The bound per rectangle in~\eqref{eq:halved} is exactly
\[
              D\bigl((|J|+2)/2+1\bigr)=D(|J_i|+2),
\]
so~\eqref{eq:inv} holds at the child. We skip empty splits. For every other split, some short interval contains \(J\), so \(k\le\log_2 n+2\). This is where the running time in Lemma~\ref{lem:split} becomes polynomial.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\draw[ink!52,thin] (0,1.8) -- (10,1.8);
\node[left] at (-.15,1.8) {\(J\)};
\draw[ink,line width=1.25pt] (0,1.8)--(10,1.8);
\foreach \x in {0,10} \draw[ink] (\x,1.69)--(\x,1.91);
\draw[ink!52,densely dashed] (5,2.05)--(5,-.14);
\node[teal,above] at (2.5,1.87) {\(J_0\)};
\node[rust,above] at (7.5,1.87) {\(J_1\)};
\draw[teal,line width=2.3pt] (0,.71)--(4.98,.71);
\draw[rust,line width=2.3pt] (5.02,.71)--(10,.71);
\fill[ink] (3.85,1.8) circle(2.25pt) node[above right] {\(R\)};
\draw[ink,->,thick] (3.85,1.67) -- (2.6,.85);
\draw[ink!52,dashed,->] (3.98,1.71) -- (7.35,.83);
\draw[teal,very thick] (1.25,.1)--(2.5,.1) node[midway,below] {\(I_{T_1}\)};
\draw[teal,very thick] (3.75,.1)--(5,.1) node[midway,below] {\(I_{T_2}\)};
\draw[rust,very thick] (7.5,.1)--(8.75,.1) node[midway,below] {\(I_{T_3}\)};
\node[teal,anchor=east] at (-.15,.71) {\(b_{J_0}(R)=2\)};
\node[rust,anchor=west] at (10.15,.71) {\(b_{J_1}(R)=1\)};
\end{tikzpicture}
\caption{Three charges to \(R\) come from rectangles starting strictly
below \(J\). The solid arrow sends \(R\) to \(J_0\), where we retain the charges for \(T_1\) and \(T_2\). The rectangle \(T_3\) can no longer reach the same slot as \(R\).}
\label{fig:costs}
\end{figure}

\paragraph{At a slot.}
All remaining costs are zero and \(|J|=1\). Every nonempty induced subgraph at \(J\) has average degree at most \(6D\). Repeatedly remove a vertex of degree at most \(6D\) and color in reverse order with \(6D+1\) fresh colors.

\begin{proof}[Proof of Theorem~\ref{thm:chi}]
Each of the \(64N\) slots uses \(4D\) colors for long intervals and \(6D+1\) for short intervals. Each color class is independent, and every postponed rectangle has the required containers. Thus a round uses \(O(\omega)\) colors and leaves depth at most \(\omega/2\). Repeat on the postponed rectangles, recomputing the intervals and using fresh colors. The geometric sum is \(O(\omega)\).

We can compute the depth by checking all pairs of left and bottom coordinates. Lemma~\ref{lem:input} takes polynomial time, and both trees together have \(O(N)=O(n)\) nodes. The bounds above give polynomial time for each round. There are \(O(\log(2n))\) rounds, and all ties can be broken by input order.
\end{proof}

\section{Labels, marks and crossings}\label{sec:geometry}

We now prove Lemma~\ref{lem:input}. A rectangle can have many neighbors crossing it in either direction. We first order the rectangles by integer labels so that the vertical member of each crossing has the smaller label. At a given scale we can then bound the number of crossings with nearby labels, except for pairs that cover one of two marked points. We will use the marks to charge these pairs separately.

\subsection{Labels and witnesses}\label{sec:labels}

Write \(R=X_R\times Y_R\). Say that an interval \emph{spans} another if it extends strictly past both ends of the other interval. A rectangle \(H\) \emph{crosses \(T\) vertically} if \(Y_H\) spans \(Y_T\) and \(X_T\) spans \(X_H\). Horizontal crossing is defined by exchanging the axes.

We use Zerbib's binary search~\cite[Section~3.1]{zerbib}. Assign integer labels \(\ell(R)\in[0,N)\) in order of nonincreasing height, breaking ties by input order. For \(z\in X_R\) and an integer \(u\in[0,N]\), put
\[
 D_R(z,u)=
   \bigl|\{A\in\F:Y_A\text{ spans }Y_R,\ z\in X_A,\ \ell(A)<u\}\bigr| .
\]
Every rectangle in this count has greater height than \(R\), so its label has already been assigned.

To compute \(\ell_z(R)\), start with \([0,N)\) and repeatedly halve the current interval. At a midpoint \(a\), choose the right half if \(D_R(z,a)\ge a\), and the left half otherwise. Stop at a unit interval and take its left endpoint. Set
\[
                 \ell(R)=\max_{z\in X_R}\ell_z(R)
       \quad\text{and choose }\xi_R\in X_R\text{ attaining the maximum.}
\]
Call \(\xi_R\) the \emph{witness} of \(R\). A \emph{scale} is a power of four from \(1\) to \(N\). The \emph{\(W\)-cells} partition \([0,N)\) into intervals \([jW,(j+1)W)\). We use three properties of the search.
\begin{enumerate}[label=(\roman*),itemsep=2pt]
\item Each visited interval \([a,b)\) satisfies
\begin{equation}\label{eq:cell}
               D_R(z,a)\ge a,\qquad D_R(z,b)<b .
\end{equation}
Initially \(D_R(z,0)=0\) and \(D_R(z,N)\le N-1\), by the depth bound at any point of \(R\) with abscissa \(z\). Each midpoint test preserves the inequalities.
\item Increasing the counts pointwise cannot decrease the output. At the first test where two searches differ, the larger counts give the right half.
\item For each scale \(W\), the search visits the \(W\)-cell containing its output, since the successive halvings from length \(N\) reach length \(W\) on a multiple of \(W\).
\end{enumerate}

\begin{lemma}[{Labels and witnesses, cf.~\cite[Lemma~6]{zerbib}}]\label{lem:label}
Suppose \(H\) crosses \(T\) vertically. Then
\[
             \ell(H)<\ell_{\xi_H}(T)\le\ell(T).
\]
If \(I\) is the \(W\)-cell containing \(\ell(H)\) and \(\ell(T)\) lies in \(I\) or the next cell, then
\begin{equation}\label{eq:witness}
     \bigl|\{A\in\F:\ell(A)\in I,\ \xi_H\in X_A,\ Y_A\text{ spans }Y_T\}\bigr| < 2W .
\end{equation}
\end{lemma}
\begin{proof}
Put \(z=\xi_H\) and \(r=\ell(H)\). Every rectangle counted for \(H\) at \(z\) is counted for \(T\), so monotonicity gives \(\ell_z(T)\ge r\). Equality would contradict~\eqref{eq:cell} at the final interval \([r,r+1)\), since \(D_T(z,r+1)\ge D_H(z,r)+1\ge r+1\).

Write \(I=[a,a+W)\). The inequalities \(r<\ell_z(T)\le\ell(T)\) place \(\ell_z(T)\) in \(I\) or the next cell. Its \(W\)-cell ends at some \(b\) with \(a+W\le b\le a+2W\). Applying~\eqref{eq:cell} to the visited cells of both searches, the count in~\eqref{eq:witness} is
\[
 D_T(z,a+W)-D_T(z,a)\le D_T(z,b)-D_H(z,a)<b-a\le2W.\qedhere
\]
\end{proof}

\subsection{The first choice of scale}\label{sec:scales}

At scale \(W>1\), a rectangle \(H\) passes the following test if there is a point \(p_H=(z_H,y_H)\in H\) with the stated property. Consider only rectangles through \(p_H\) whose labels belong to the \(W\)-cell of \(\ell(H)\). At least \(4W\) of them must meet the top side of \(H\), and at least \(4W\) must meet its bottom side. A rectangle may count toward both bounds.

Zerbib~\cite[Section~3.2]{zerbib} removes rectangles at successive scales. We test each scale against the full family \(\F\). Let \(r_H\) be the largest scale at which \(H\) passes and fix a point witnessing this test. If no scale passes, set \(r_H=1\) and choose any point of \(H\). The endpoints of \(X_H\times\{y_H\}\) are the two \emph{marks} of \(H\). The final interval of \(H\) will have length at least \(r_H\).

\begin{lemma}[{Local depth, cf.~\cite[(4)]{zerbib}}]\label{lem:depth}
For every scale \(W\) and every interval of length at most \(2W\), the rectangles with \(r_H\le W\) and labels in that interval have depth at most \(64W\).
\end{lemma}
\begin{proof}
For \(W=N\) the global depth bound suffices. Otherwise fix a point \(p\) and a \(4W\)-cell. If more than \(32W\) of the rectangles in question cover \(p\) and have labels in this cell, choose one outside both the \(16W\) highest top sides and the \(16W\) lowest bottom sides. Each of the former rectangles meets its top side, since they all contain \(p\), and each of the latter meets its bottom side. It therefore passes at scale \(4W\), a contradiction. The label interval meets at most two \(4W\)-cells.
\end{proof}

The next lemma extends the range of label differences in Zerbib's crossing bound~\cite[Lemma~7]{zerbib} from \(W/2\) to differences strictly below \(W\).

\begin{lemma}[Crossings at the first scale]\label{lem:base}
Fix a rectangle \(T\) and a scale \(W\). At most \(256W\) rectangles \(H\) cross \(T\) vertically and satisfy
\[
          r_H=W,\qquad 0<\ell(T)-\ell(H)<W,\qquad y_H\notin Y_T .
\]
\end{lemma}
\begin{proof}
For \(W=1\) the label inequalities are impossible. Otherwise the labels being counted lie in at most two \(W\)-cells. Fix one such cell \(I\). The label of \(T\) lies in \(I\) or the next cell.

Let \(E\) be the set of witnesses of \emph{all} rectangles crossing \(T\) vertically with labels in \(I\), regardless of scale. Put \(u=\min E\) and \(v=\max E\). We claim that \(X_H\) contains \(u\) or \(v\) for each \(H\) counted in this cell. Otherwise \(X_H\subset(u,v)\), since \(\xi_H\in E\). Let \(\xi^-,\xi^+\) be the nearest witnesses in \(E\) weakly to the left and right of \(z_H\), respectively.

Suppose \(y_H\) is above \(Y_T\) (Figure~\ref{fig:witness}). Each rectangle \(A\) counted in the bottom-side test at \(p_H\) spans \(Y_T\) vertically. If \(A\) crosses \(T\) vertically, then \(\xi_A\in E\). Otherwise \(X_A\) reaches an endpoint of \(X_T\) from \(z_H\), passing through \(u\) or \(v\). Thus \(X_A\) contains \(z_H\) and a witness in \(E\), so it contains \(\xi^-\) or \(\xi^+\). Applying~\eqref{eq:witness} at these two witnesses gives strictly fewer than \(4W\) rectangles, a contradiction. If \(y_H\) is below \(Y_T\), use the top side instead.

For any \(y\in Y_T\), the two points \((u,y),(v,y)\) therefore meet all rectangles counted in this cell. Lemma~\ref{lem:depth} gives at most \(2\cdot64W\) per cell. There are at most two cells.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.91cm,y=.88cm,font=\small,line join=round]
  \filldraw[fill=ink!7,draw=ink,thick] (0,0) rectangle (11,1.07);
  \filldraw[fill=teal!9,draw=teal,thick] (4.15,-.55) rectangle (6.48,2.56);
  \filldraw[fill=rust!7,fill opacity=.58,draw=rust,very thick] (2.22,-.85) rectangle (5.58,2.22);
  \foreach \x/\t in {1.12/u,3.20/{\xi^-},6.05/{\xi^+},9.58/v}{
     \draw[ink!70,densely dashed] (\x,-1.05) -- (\x,2.16);
     \node[below,ink] at (\x,-1.06) {\(\t\)};
  }
  \draw[teal,very thick] (4.15,1.53)--(6.48,1.53);
  \foreach \x in {4.15,6.48} \fill[teal] (\x,1.53) circle (2pt);
  \fill[black] (4.81,1.53) circle (1.8pt);
  \node[above right,inner sep=2.9pt] at (4.81,1.53) {\(p_H\)};
  \node[ink] at (10.52,.53) {\(T\)};
  \node[above,teal] at (5.32,2.56) {\(H\)};
  \node[rust] at (2.65,1.68) {\(A\)};
  \draw[black!55,thin,densely dotted] (4.81,1.46)--(4.81,-1.05);
  \node[below] at (4.81,-1.06) {\(z_H\)};
\end{tikzpicture}
\caption{Lemma~\ref{lem:base} when \(y_H>\max Y_T\). The extreme witnesses are \(u,v\). The two nearest to \(z_H\) on either side are \(\xi^-,\xi^+\). A rectangle \(A\) counted in the bottom-side test covers one of these in projection, here \(\xi^-\).}
\label{fig:witness}
\end{figure}

\section{Choosing the intervals}\label{sec:assign}

We would like to give \(R\) an interval of length \(r_R\). Lemma~\ref{lem:base} controls vertical crossings at this scale. The difficulty is that many rectangles from much larger scales can still meet \(R\). We give \(R\) a longer interval if too many of them would charge it. The choice of sign will ensure that the new crossings created by this change can be counted using the old ones.

\subsection{Which pairs can cause a charge?}\label{sec:arrows}

Use \(+\) for the vertical direction and \(-\) for the horizontal direction. Write \(S\arr{d}T\) if \(S\) spans \(T\) in direction \(d\) and at least one endpoint of \(S\) in the other direction lies in the corresponding projection of \(T\). For example,
\[
 S\arr{+}T\quad\Longleftrightarrow\quad
 Y_S\text{ spans }Y_T\ \text{ and an endpoint of }X_S\text{ lies in }X_T .
\]
If \(X_T\) spans \(X_S\), the arrow is a \emph{proper crossing}. Otherwise \(X_S\) contains an endpoint of \(X_T\), so \(S\) contains one of the two bottom corners of \(T\). For a horizontal arrow that is not a proper crossing, use the two left corners.

Once \(S\) is assigned an interval of length \(s_S\), we know which arrows it keeps. We omit its vertical arrow to \(T\) if \(s_S=r_S\) and \(y_S\in Y_T\). In this case \(T\) covers a mark of \(S\), so we can charge the pair to \(S\). Retain every other arrow. A retained arrow from \(S\) to \(T\) is a possible charge to \(T\).

\subsection{Where to put an interval}\label{sec:shift}

Read the labels in either order by writing
\[
                 \ell_+(R)=\ell(R),\qquad \ell_-(R)=N-1-\ell(R).
\]
By Lemma~\ref{lem:label}, a proper crossing \(S\arr{d}T\) satisfies \(\ell_d(S)<\ell_d(T)\).

To assign a rectangle \(R\), we choose a scale \(s_R\ge r_R\) and a sign \(\sigma_R\). On the line of that sign, take the unique node \(I_R\) of length \(s_R\) containing the position
\begin{equation}\label{eq:shift}
              a_R=16\ell_{\sigma_R}(R)+8s_R .
\end{equation}
This position is in \([0,32N)\). We have spaced the labels 16 units apart and shifted the position forward by eight interval lengths (Figure~\ref{fig:shift}).

Suppose \(I_S\) and \(I_T\) overlap on line \(e\), where \(U=s_S>s_T=W\). Then \(U\ge4W\) and \(|a_S-a_T|<U\). By~\eqref{eq:shift},
\begin{equation}\label{eq:nearorder}
        0<\ell_e(T)-\ell_e(S)<U .
\end{equation}
Indeed, 16 times the difference lies between \(8(U-W)-U\) and \(8(U-W)+U\). Thus if the pair crosses properly, the arrow from \(S\) to \(T\) must have direction \(e\). With equal lengths we still have \(|\ell(S)-\ell(T)|<U\), and we can order a proper crossing to have direction \(e\).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,x=.019cm,y=1cm,>=Stealth]
  \draw[ink!40,thin] (42,0)--(666,0);
  \draw[ink!38,dashed] (576,-.72)--(576,1.85) (640,-.72)--(640,1.85);
  \draw[teal,line width=3.8pt] (576,1.28)--(640,1.28);
  \draw[rust,line width=3.8pt] (592,.38)--(608,.38);
  \draw[ink!62] (64,1.21)--(64,1.37) (464,.31)--(464,.47);
  \draw[ink,->] (64,1.28)--node[midway,above] {\(8\cdot64\)} (571,1.28);
  \draw[ink,->] (464,.38)--node[midway,above] {\(8\cdot16\)} (588,.38);
  \foreach \x in {64,464,576,640}{
    \draw[ink!65] (\x,-.07)--(\x,.07);
    \node[below,ink] at (\x,-.08) {\(\x\)};
  }
  \node[left,teal] at (64,1.28) {\(S\)};
  \node[left,rust] at (464,.38) {\(T\)};
  \node[above,teal] at (608,1.39) {\(I_S\)};
  \node[anchor=west,rust] at (612,.38) {\(I_T\)};
  \foreach \x/\y in {576/1.28,592/.38} \fill[ink] (\x,\y) circle (1.9pt);
\end{tikzpicture}
\caption{The rectangles \(S,T\) have labels \(4,29\) on the same line and lengths \(64,16\). Their starting positions before the shift are \(64,464\). The dots mark the shifted positions \(576,592\), giving \(I_S=[576,640)\) and \(I_T=[592,608)\).}\label{fig:shift}
\end{figure}

\subsection{When to increase the length}\label{sec:rule}

Process the scales \(W=N,N/4,\ldots,1\). At the start of a scale call a rectangle \emph{waiting} if it has yet to be assigned. For each waiting rectangle \(T\) and direction \(d\), let \(n_W^d(T)\) count the previously assigned \(S\) with
\begin{equation}\label{eq:trigger}
  s_S\ge16W,\qquad
  |16\ell_{\sigma_S}(T)-a_S|\le 2s_S+16W,\qquad
  S\arr{d}T\text{ retained}.
\end{equation}
The middle test uses the sign of \(S\), since we have yet to choose a sign for \(T\). It allows some extra distance. If \(T\) is assigned length \(W\) and \(I_T\) overlaps \(I_S\), then the distance is less than \(s_S+8W\).

Put \(\Theta=2^{16}\). Make the following decisions simultaneously at scale \(W\).
\begin{enumerate}
\item If \(r_T=W\), assign \(T\) length \(W\) and sign \(+\).
\item Otherwise, if \(n_W^d(T)\ge\Theta W\) for some \(d\), assign \(T\) length \(W\) and sign \(d\). Call this a \emph{promotion}. Prefer \(+\) if both directions qualify.
\item Otherwise \(T\) waits for the next scale.
\end{enumerate}
In particular \(T\) is assigned by scale \(r_T\). The rectangles waiting at the start of scale \(W\) are exactly those with \(s_T\le W\). All of them have \(r_T\le W\).

\begin{lemma}\label{lem:node-depth}
The assignment satisfies Lemma~\ref{lem:input}\ref{it:depth} with \(C=128\).
\end{lemma}
\begin{proof}
Fix a node \(J\) of length \(v\). For \(v\ge N\) the global bound suffices. Otherwise, let \(W\) be the least power of four at least \(v\). Since \(v\) is a power of two, \(W\le2v\). The rectangles with \(I_R\subseteq J\) have the same sign and satisfy \(r_R\le s_R\le v\). Their positions \(a_R\) lie in \(J\). By~\eqref{eq:shift} their labels lie in an interval of length at most \((v+8v)/16<v\), even if the label order is reversed. Lemma~\ref{lem:depth} gives depth at most \(64W\le128v\).
\end{proof}

\subsection{Counting the effect of promotions}\label{sec:charge}

A rectangle \(T\) is promoted as soon as its count reaches the threshold. We need to show that the count cannot jump far above the threshold in one step. In particular, we have to control the arrows sent by rectangles that have just been promoted.

\begin{lemma}\label{lem:promotion}
Fix a scale \(W\), a rectangle \(T\) waiting at \(W\), and a direction \(d\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:n} We have \(n_W^d(T)\le5\Theta W\), even if we replace \(16W\) by \(64W\) in the distance test in~\eqref{eq:trigger}.
\item\label{it:g} At most \(1024W\) rectangles \(R\) assigned at scale \(W\) send a retained arrow \(R\arr{d}T\) and satisfy
\begin{equation}\label{eq:wide}
              0<\ell_{\sigma_R}(T)-\ell_{\sigma_R}(R)<W .
\end{equation}
\end{enumerate}
\end{lemma}

\pagebreak[3]
\begin{proof}
We proceed from large scales to small ones. At each scale we first use (b) at larger scales to prove (a), then use (a) at the current scale to prove (b).

\emph{Earlier scales.}
Consider the enlarged count in (a). Sources of length at least \(64W\) were counted at scale \(4W\) with the original distance test. Since \(T\) was still waiting after that scale, there are fewer than \(4\Theta W\) such sources. If \(4W>N\), the count is empty.

The only remaining length is \(U=16W\). For a source \(S\) of this length and sign \(e\), the enlarged distance test gives
\[
        |16\ell_e(T)-a_S|\le 2U+64W=6U .
\]
Since \(a_S=16\ell_e(S)+8U\), we have \(0<\ell_e(T)-\ell_e(S)<U\). Thus (b) at the earlier scale \(U\) bounds the number of these sources by \(1024U\le\Theta W\). There are none if \(U>N\). This proves (a).

\emph{The current scale.}
Consider the arrows in (b). All sources \(R\) have \(r_R\le W\), and by~\eqref{eq:wide} their labels are within \(W\) of \(\ell(T)\). If an arrow is not a proper crossing, \(R\) covers one of two fixed corners of \(T\) determined by \(d\). Lemma~\ref{lem:depth} bounds these sources by \(128W\).

For a proper crossing the direction \(d\) must equal \(\sigma_R\), by Lemma~\ref{lem:label} and~\eqref{eq:wide}. If \(s_R=r_R\), this sign is \(+\). Since the arrow was retained, \(y_R\notin Y_T\). Lemma~\ref{lem:base} bounds these sources by \(256W\).

It remains to count the promoted rectangles \(R\) crossing \(T\) properly in direction \(d\). Each such \(R\) was promoted by at least \(\Theta W\) rectangles \(S\) counted in \(n_W^d(R)\). We claim that every such \(S\) also occurs in the enlarged count in (a) for \(T\).

Indeed, the projection along \(d\) shrinks from \(R\) to \(T\), so \(S\) still spans it. The other projection expands, so it still contains an endpoint of \(S\) (Figure~\ref{fig:prop}). For a vertical arrow, a mark outside \(Y_R\) stays outside \(Y_T\). Thus \(S\arr{d}T\) is retained. Changing the target from \(R\) to \(T\) increases the distance in~\eqref{eq:trigger} by at most \(16|\ell(R)-\ell(T)|<16W\). This proves the claim, so there are at most \(5\Theta W\) distinct \(S\).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.92cm,y=.78cm,font=\small,line join=round]
  \begin{scope}
    \filldraw[fill=ink!6,draw=ink,thick] (0,.98) rectangle (6.0,1.9);
    \filldraw[fill=teal!8,fill opacity=.68,draw=teal,thick] (1.6,.42) rectangle (4.6,2.74);
    \filldraw[fill=rust!9,fill opacity=.58,draw=rust,thick] (2.55,0) rectangle (3.43,3.25);
    \node[ink] at (.40,1.44) {\(T\)};
    \node[teal] at (2.05,2.35) {\(R\)};
    \node[rust] at (2.99,2.91) {\(S\)};
    \draw[ink!64,densely dashed] (.81,1.44)--(6,1.44);
    \foreach \x in {2.55,3.43} \fill[rust] (\x,1.44) circle (2.2pt);
    \node[below] at (3,-.12) {Both endpoints lie in \(X_R\)};
  \end{scope}
  \begin{scope}[xshift=7cm]
    \filldraw[fill=ink!6,draw=ink,thick] (0,.98) rectangle (5.6,1.9);
    \filldraw[fill=teal!8,fill opacity=.68,draw=teal,thick] (1.6,.42) rectangle (3.8,2.74);
    \filldraw[fill=rust!9,fill opacity=.58,draw=rust,thick] (2.55,0) rectangle (6.4,3.25);
    \node[ink] at (.40,1.44) {\(T\)};
    \node[teal] at (2.05,2.35) {\(R\)};
    \node[rust] at (5.94,2.91) {\(S\)};
    \draw[ink!64,densely dashed] (.81,1.44)--(6.4,1.44);
    \foreach \x in {2.55,6.4} \fill[rust] (\x,1.44) circle (2.2pt);
    \node[below] at (3.2,-.12) {Only one endpoint lies in \(X_R\)};
  \end{scope}
\end{tikzpicture}
\caption{A vertical arrow from \(S\) to \(R\) followed by a proper vertical crossing from \(R\) to \(T\). The arrow from \(S\) to \(T\) need not be proper. For fixed \(S,T\), every possible \(R\) covers at least one of the two dots at a height in \(Y_T\).}\label{fig:prop}
\end{figure}

For each fixed \(S\), choose one coordinate in the projection of \(T\) along \(d\). Combine it with the two endpoints of \(S\) in the other direction to get two points. Every intermediate \(R\) covers at least one of these points. Lemma~\ref{lem:depth} therefore gives at most \(128W\) choices of \(R\) per \(S\). Counting pairs \((S,R)\), the number of promoted rectangles in question is at most
\[
              \frac{(5\Theta W)(128W)}{\Theta W}=640W .
\]
The three bounds add up to \(1024W\), proving (b).
\end{proof}

\subsection{Charging intersecting pairs}\label{sec:chargeproof}

\begin{proof}[Proof of Lemma~\ref{lem:input}]
Part~\ref{it:depth} is Lemma~\ref{lem:node-depth}. For part~\ref{it:charge}, consider an intersecting pair with overlapping intervals on line \(e\). Write \(S,T\) for its members so that \(U=s_S\ge s_T=W\). Skip exceptional pairs. At equal lengths, if either member contains a corner of the other, order them so that \(T\) contains a corner of \(S\). If neither does, each rectangle spans the other on one axis, so the crossing is proper. Order them so that \(S\arr{e}T\). Break any remaining tie by input order.

If \(T\) contains a corner of \(S\), charge \(S\). Otherwise \(S\) sends an arrow to \(T\). Indeed, on at least one axis neither endpoint of \(S\) lies in the projection of \(T\). Since they intersect, \(S\) spans \(T\) on this axis. It cannot span \(T\) on both axes, by the exception and our tie rule. If the arrow was omitted, \(T\) contains a mark of \(S\), and we charge \(S\). For a retained arrow charge \(T\).

\emph{Charges to the first member.}
Fix \(S\). Each such partner \(T\) has \(r_T\le U\) and \(|\ell(T)-\ell(S)|<U\) by~\eqref{eq:nearorder} and the equal-length case. It covers one of the four corners or two marks of \(S\). By Lemma~\ref{lem:depth} we have at most \(6\cdot64U\) such charges.

\emph{Charges to the second member.}
Fix \(T\). For \(U\ge16W\), overlap implies the distance test in~\eqref{eq:trigger}. Lemma~\ref{lem:promotion}(a) gives at most \(2\cdot5\Theta W\) charges, allowing both directions.

For \(U=4W\), inequality~\eqref{eq:nearorder} gives~\eqref{eq:wide}, and \(T\) was waiting at \(U\). For \(U=W\), only proper crossings can charge the second member, and~\eqref{eq:wide} follows from the tie rule and Lemma~\ref{lem:label}. Hence Lemma~\ref{lem:promotion}(b) bounds the contribution from these two lengths by \(2\cdot1024(4W+W)\).

Adding the two kinds of charges for a fixed rectangle \(R\) gives at most
\[
        (6\cdot64 + 10\Theta + 10\cdot1024)s_R\le 2^{21}|I_R| .
\]
Thus \(A=2^{21}\) suffices.

\emph{Construction time.}
For the label search it suffices to try all horizontal coordinates of vertical sides and one coordinate between each consecutive pair. For the marking test use the analogous grid on both axes. On each resulting point, segment or open cell, the rectangles containing a test point are fixed. Equivalently one may use endpoint ranks and midpoints, so only comparisons of the input coordinates are needed. All counts at each of the \(O(\log(2N))\) scales, and the final charges, can be computed by scanning rectangles and pairs. All scale, label and slot indices use \(O(\log(2N))\) bits. This gives the stated polynomial bound.
\end{proof}

\paperpart{II}{The modified guillotine dynamic program}

\section{The local packing problem}\label{sec:local}

In the modified program a box can contribute several rectangles and still leave space for lighter rectangles. We must choose the rectangles and the spaces reserved for them at the same time.

We use the open rectangles obtained by ranking endpoints in Section~\ref{sec:rank}. A \emph{box} is an open axis-parallel rectangular region. Write \(X_R,Y_R\) for the projections of a box or rectangle \(R\).

\subsection{Candidates and blocks}\label{sec:candidates}

Fix a box \(Q\). On each axis we specify at most \(g\) coordinates, called \emph{anchors}, including the two walls of \(Q\) on that axis. An \emph{anchor gap} is the open interval between consecutive anchors. An endpoint is \emph{public} if it is an anchor.

A family of intervals is \emph{laminar} if any two intersecting intervals are nested. Its \emph{height} is the maximum number of intervals in a chain of strict inclusions. Fix a laminar family of intervals on the \(y\)-axis with public endpoints.

Every \emph{candidate} is an open rectangle in \(Q\) with an anchor in each open projection. Candidates have values and come in two kinds.
\begin{itemize}
\item An \emph{ordinary candidate} represents an input rectangle from the weight group being processed.
\item A \emph{protected candidate} represents a box reserved for lighter rectangles. Its vertical projection belongs to the fixed laminar family. We call its value the \emph{price} of the box.
\end{itemize}
In a packing of candidates, write \(a\) for the sum of the ordinary values and \(p\) for the sum of the protected prices.

\paragraph{Blocks.}
Number the anchors consecutively on each axis. Replace an endpoint in the gap between anchors \(i\) and \(i+1\) by \(i+1/2\). At anchor \(i\), replace a start by \(i+1/4\) and an end by \(i-1/4\). The resulting closed rectangle is the candidate's \emph{block}. A \emph{type} specifies the block and the kind of candidate. A \emph{placement} specifies the actual coordinates and value of a candidate of that type.

Each block has positive area because each open projection contains an anchor. Rounding preserves the order of disjoint open projections, though the resulting closed projections may touch. Intersecting open projections give intersecting closed projections. An end and a start round to the same coordinate only when both lie in the same anchor gap. Comparing endpoints on the two axes gives three useful consequences.
\begin{enumerate}
\item\label{block:apart} The blocks of a packing have pairwise disjoint interiors. Conversely, disjoint closed blocks imply that the actual rectangles are disjoint.
\item\label{block:side} If two blocks share a side segment of positive length, the actual rectangles are disjoint exactly when their projections perpendicular to the segment are disjoint in the order of the blocks.
\item\label{block:protect} In a packing, any contact with a protected block is along a vertical side and has positive length. Its two \(y\)-endpoints are public, so neither can round to the opposite kind of endpoint of another block.
\end{enumerate}
The \emph{contact graph} joins two members of a packing if their closed blocks meet, even at a point. No two blocks in a packing can have the same lower left corner. There are at most \(2(g+1)\) possible start coordinates on each axis, so each packing has at most \(G=4(g+1)^2\) members.

\subsection{The local guarantee}\label{sec:comparison}

A \emph{comparison packing} is a packing in which the protected blocks are pairwise disjoint as closed sets and each touches at most two ordinary blocks. The algorithm receives the candidates and anchors, without the comparison packing. It must return packings of disjoint open rectangles. The extra conditions on the closed blocks apply only to the comparison.

\begin{theorem}[Local packing]\label{th:local}
Fix \(0<\alpha<1/10\) and an integer \(d\ge 1\). Let \(Q\) have at most \(g\) anchors per axis, including the walls. Suppose the laminar family has height at most \(d\) and the \(n_Q\) candidates have integer values in \([0,J]\). Let \(\mathcal L\) be the total encoding length, including the anchors and intervals. One can find a list of feasible packings in time
\[
 (n_Q+\mathcal L+g+J)^{O_{d,\alpha}(1)}
       2^{O_{d,\alpha}(\log^5(g+J+2))}.
\]
For every comparison packing of ordinary weight \(a\) and protected price \(p\), some packing on the list has ordinary weight at least \((1-\alpha)a\) and protected price at least \(p\).
\end{theorem}

In the dynamic program a protected price is a table entry for a lighter group. The entry may be used in many subsequent groups, so we need its full value each time. An ordinary weight enters the table in just one group and incurs the factor \(1-\alpha\) only there. The theorem also applies with the axes exchanged.

\section{The modified guillotine dynamic program}\label{sec:dp}

The program runs \(\tau\) trials, each with two orientations of the cuts. The two orientations use the same weight groups, and each trial changes which rectangles are omitted between consecutive groups. We choose a rational \(0<\alpha<\min\{1/20,\eps/(10(2+\eps))\}\) and set
\[
 \begin{split}
 \tau&=\ceil{1/\alpha},\qquad k=32(\tau+3)+1,\\
 D&=k+\ceil{100/\alpha}+\ceil{\log_2(n/\alpha)},\\
 L_0&=D^4,\qquad \Gamma=L_0^8=D^{32}.
 \end{split}
\]
For fixed \(\eps\), \(D=O_\eps(1+\log n)\). We use \(D\) to bound the number of groups, the number of children of a band and the number of times we can halve a nonempty family. The term \(\ceil{100/\alpha}\) ensures that \(46/D\le\alpha\) in Lemma~\ref{le:union}. In Section~\ref{sec:points} we cover the rectangles by weighted points of total weight at most \(D\OPT\). Table~\ref{tab:parameters} summarizes the parameters.

\begin{table}[!htb]
\centering\small
\caption{Parameters for one trial. The quantities in the last four rows refer to a fixed group \(j\).}\label{tab:parameters}
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll l@{}}
\toprule
Symbol & Meaning & Value or bound\\
\midrule
\(\alpha\) & Accuracy in the local problem & \(0<\alpha<\min\{1/20,\eps/(10(2+\eps))\}\)\\
\(\tau\) & Number of trials & \(\ceil{1/\alpha}\)\\
\(k\) & Band tree height bound & \(32(\tau+3)+1\)\\
\(D\) & Groups and bound on children per band & \(O_\eps(1+\log n)\)\\
\(L_0\) & Denominator in the cheap cut test & \(D^4\)\\
\(\Gamma\) & Ratio between bucket thresholds & \(L_0^8=D^{32}\)\\
\midrule
\(m_j,M_j\) & Weight limits in group \(j\) & \(m_j=w_{\max}\Gamma^{r-j\tau},\ M_j=\Gamma^\tau m_j\)\\
\(\lambda_j\) & Upper bound on each lighter weight & \(m_j/\Gamma\)\\
\(g,G\) & Anchors per axis and packing size & \(g=2+\Gamma^{\tau+2},\ G=4(g+1)^2\)\\
\(J\) & Largest allowed integer value & \(\ceil{G\Gamma^{\tau+1}/\alpha}\)\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Point weights for the grid}\label{sec:points}

We assign nonnegative weights to at most \(n\) points. If \(\mu(A)\) denotes the total weight of points in \(A\), we require
\begin{equation}\label{eq:measure}
  \mu(R)\ge w_R\quad(R\in\R),\qquad
  \mu(\mathbb R^2)\le(1+\ceil{\log_2 n})\OPT.
\end{equation}
As the members of a packing in a box \(Q\) are disjoint, their total weight is at most \(\mu(Q)\). We construct the points by a covering version of the divide-and-conquer algorithm of Agarwal, van Kreveld and Suri~\cite{aks}.

Use the closed ranked rectangles for the construction. Draw a vertical line at a median left endpoint and process the rectangles meeting it. Recurse separately on the rectangles strictly to its left and strictly to its right. Each recursive call has at most half as many rectangles.

On the line, process the closed intervals \([a,b]\) in decreasing order of \(a\). If the interval has weight \(w\) and already contains point weight \(u\), add \(\max\{0,w-u\}\) at height \(a\). The interval now contains weight at least \(w\), and later steps can only add weight.

For any threshold, the point weight strictly above the threshold equals the weight of some disjoint subfamily of processed intervals wholly above it. This also holds for the entire line. Before processing any interval, the empty subfamily suffices. Suppose we add a positive amount at \(a\). Every suffix of the line containing \(a\) now contains all the point weight, since no point lies lower. This weight equals \(w\) plus the previous point weight strictly above \(b\). By induction we can take \([a,b]\) together with a disjoint subfamily strictly above \(b\). All other suffixes are unchanged.

Thus each line costs at most the weight of a packing of the rectangles meeting it. At each recursion depth these packings lie in disjoint vertical strips, so their total weight is at most \(\OPT\). There are at most \(1+\ceil{\log_2 n}\) depths, with at most one point added per rectangle. Finally, add \(1/2\) to both coordinates of each point. Both coordinates were integer starts and no end equals a start. Hence the incidences with closed rectangles before the shift are exactly the incidences with open rectangles after it. The shifted points lie on no input side line. This proves~\eqref{eq:measure}.

\subsection{Weight groups}\label{sec:groups}

We discard rectangles of weight below \(\alpha w_{\max}/n\), where \(w_{\max}\) is the largest input weight. This costs at most \(\alpha\OPT\). Give each remaining rectangle \(R\) the unique bucket index \(i\ge 0\) for which
\[
         \Gamma^i w_R\le w_{\max}<\Gamma^{i+1}w_R .
\]
Since \(w_{\max}/w_R\le n/\alpha\), all indices are less than \(D-4\). In trial \(r\in\{0,\ldots,\tau-1\}\) omit the buckets with \(i+r\equiv 0\pmod{\tau}\). Each rectangle is omitted in exactly one trial. By averaging, some trial loses at most \(\OPT/\tau\le\alpha\OPT\) from a fixed optimum in this step.

A \emph{group} consists of the buckets between consecutive omissions. Number the groups \(j=1,\ldots,D\) from heavy to light, allowing empty groups. Group \(j\) consists of buckets with \((j-1)\tau<i+r<j\tau\). While processing group \(j\) we call its rectangles \emph{current} and those of later groups \emph{lighter}. Set
\[
 m_j=w_{\max}\Gamma^{r-j\tau},\qquad M_j=\Gamma^\tau m_j,\qquad
 \lambda_j=m_j/\Gamma.
\]
Every current rectangle has weight in \((m_j,M_j]\). Later groups have \(i\ge j\tau+1-r\), so
\begin{equation}\label{eq:spread}
 M_j/m_j=\Gamma^\tau,\qquad w_R\le\lambda_j\quad
       \text{for every lighter rectangle }R .
\end{equation}
Within a fixed group we abbreviate \(m_j,M_j,\lambda_j\) to \(m,M,\lambda\).

\subsection{The two grids}\label{sec:grids}

On each axis we list the input endpoint ranks, the coordinates of the shifted points in~\eqref{eq:measure}, and the walls of a strictly enclosing box. By~\eqref{eq:measure}, each rectangle contains a shifted point of positive weight. We choose one such point per rectangle and call its coordinates the \emph{designated interior coordinates} of that rectangle. The resulting pair of lists gives the \emph{global grid}. A grid box is an open box with sides on this grid.

For group \(j\), call a grid box \(Q\) small if
\begin{equation}\label{eq:small}
                         \mu(Q)\le\Gamma M_j .
\end{equation}
Inside a small box \(Q\) we choose a coarser grid for the local algorithm. On each axis we scan the shifted points in \(Q\) in increasing order of that coordinate, combining weights at ties. When their accumulated weight first reaches \(\lambda\), we take that coordinate as an anchor and restart the sum at zero. We also include the walls of \(Q\). Each internal anchor accounts for at least \(\lambda\) point weight, so by~\eqref{eq:spread} the number of anchors per axis is at most
\[
                    g=2+\Gamma^{\tau+2}.
\]
The point weight in the open strip over any anchor gap is less than \(\lambda\). Therefore, for any packing \(F\) in \(Q\) and any \(x\)-anchor gap \(I\),
\begin{equation}\label{eq:anchorgap}
       \sum_{R\in F:\,X_R\subseteq I}w_R
              \ \le\ \mu(I\times Y_Q)<\lambda .
\end{equation}
The same bound holds on the \(y\)-axis. Since a current rectangle weighs more than \(m>\lambda\), it contains an anchor in each open projection.

Make the \(y\)-gaps the leaves, in order, of a tree of height at most \(k\) and at most \(D\) children per node. Since \(D^{k-1}=\Gamma^{\tau+3}\), we can take a prefix of the leaves of a complete tree, prune empty subtrees and suppress nodes with one child. Each node gives a \emph{band}, the open interval spanned by its gaps (Figure~\ref{fig:grid}). These bands are laminar. The other orientation uses the \(x\)-gaps.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.55cm,y=.46cm,font=\small,
    guide/.style={ink!55,line width=.42pt,dash pattern=on 2.5pt off 2pt},
    level/.style={teal,line width=.74pt},
    pt/.style={circle,fill=ink,inner sep=1.35pt},
    endpoint/.style={circle,draw=teal,fill=white,inner sep=1.6pt,line width=.68pt}]
  \fill[rust!8] (1,0) rectangle (6.5,4.5);
  \foreach \x in {2.5,4.5,6.5}{
    \draw[guide] (\x,0)--(\x,9) (0,\x)--(9,\x);
    \node[below,inner sep=3pt,font=\footnotesize] at (\x,0) {\(\x\)};
    \node[left,inner sep=3pt,font=\footnotesize] at (0,\x) {\(\x\)};
  }
  \draw[ink] (0,0) rectangle (9,9);
  \node[above left,inner sep=4pt,ink] at (9,0) {\(Q\)};
  \draw[rust,line width=.87pt] (1,0) rectangle (6.5,4.5);
  \node[rust] at (5.55,1.5) {\(E\)};
  \node[below,rust,inner sep=3pt,font=\footnotesize] at (1,0) {\(1\)};
  \foreach \x/\y/\w in {.5/2.5/1,2.5/.5/3,3.5/4.5/2,4.5/3.5/2,5.5/6.5/3,6.5/5.5/1,7.5/7.5/1}{
    \node[pt] at (\x,\y) {};
    \node[above right,font=\footnotesize,inner sep=1.6pt,ink] at (\x,\y) {\(\w\)};
  }
  \foreach \j/\a/\b in {1/0/2.5,2/2.5/4.5,3/4.5/6.5,4/6.5/9}{
    \draw[ink!70,line width=.55pt] (9.2,\a+.12)--(9.2,\b-.12);
    \node[anchor=west,inner sep=1.6pt] at (9.24,{(\a+\b)/2}) {\(I_{\j}\)};
  }
  \draw[level] (10.65,1.25)--(12.45,2.375)--(10.65,3.5)
    (10.65,5.5)--(12.45,6.625)--(10.65,7.75)
    (12.45,2.375)--(14.1,4.5)--(12.45,6.625);
  \foreach \y in {1.25,3.5,5.5,7.75} \node[endpoint] at (10.65,\y) {};
  \foreach \x/\y in {12.45/6.625,14.1/4.5} \node[endpoint] at (\x,\y) {};
  \node[circle,inner sep=2pt,fill=rust] at (12.45,2.375) {};
  \node[rust,below right,inner sep=2.7pt] at (12.45,2.375) {\(Y_E\)};
  \node at (4.5,-1.6) {(a) Anchors for \(\lambda=4\)};
  \node at (12,-1.6) {(b) Bands};
  \begin{scope}[shift={(17,0)},x=1.04cm,y=1.035cm]
    \fill[rust!9] (.5,.25) rectangle (2.75,1.75);
    \foreach \x in {1,2,3} \draw[guide] (\x,0)--(\x,4) (0,\x)--(4,\x);
    \foreach \x in {0,1,2,3,4}{
       \node[below,font=\footnotesize,inner sep=3pt] at (\x,0) {\(\x\)};
       \node[left,font=\footnotesize,inner sep=3pt] at (0,\x) {\(\x\)};
    }
    \draw[ink] (0,0) rectangle (4,4);
    \draw[rust,line width=.87pt] (.5,.25) rectangle (2.75,1.75);
    \node[fill=rust!9,text=rust,inner sep=1.5pt] at (1.625,1) {\(B(E)\)};
    \node at (2,-.71) {(c) The block of \(E\)};
  \end{scope}
\end{tikzpicture}
\caption{In these local coordinates the dots show points, labeled by weight. On each axis the sum reaches \(4\) at \(2.5\), \(4.5\) and \(6.5\). The marked node spans the first two \(y\)-gaps. The protected box \(E=(1,6.5)\times(0,4.5)\) uses this band. Numbering the anchors from \(0\) gives \(B(E)=[1/2,11/4]\times[1/4,7/4]\).}
\label{fig:grid}
\end{figure}

\subsection{Entries and prices}\label{sec:entries}

For each group \(j\) and grid box \(Q\) the table stores a packing inside \(Q\) drawn from group \(j\) and later groups. Its weight is \(V_j(Q)\). The price of a box \(E\) reserved for lighter rectangles is \(V_{j+1}(E)\).

\begin{procedure}{Modified guillotine dynamic program}\label{alg:global}
For each trial \(r=0,\ldots,\tau-1\) and each orientation, initialize \(V_{D+1}(Q)=0\) with the empty packing for every grid box. Process \(j=D,\ldots,1\) and, within a group, process boxes in order of increasing area. For \(V_j(Q)\), keep the heaviest packing among the following choices.
\begin{enumerate}
\item Take the packing for \(V_{j+1}(Q)\).
\item For every choice of at most four pairwise disjoint proper grid subboxes \(E\) of \(Q\), combine their packings for \(V_j(E)\).
\item If \(Q\) is small, use the current rectangles in \(Q\) as ordinary candidates. Use all grid boxes \(E\subseteq Q\) satisfying the conditions for protected candidates in Section~\ref{sec:candidates}, with the bands of \(Q\) as the laminar family. Give \(E\) price \(V_{j+1}(E)\).

Replace each value \(v\) by \(\floor{vG/(\alpha m)}\), where \(G=4(g+1)^2\). Apply Theorem~\ref{th:local} with \(d=k\) and \(J=\ceil{G\Gamma^{\tau+1}/\alpha}\). In each packing on its list, replace each chosen \(E\) by the packing stored for \(V_{j+1}(E)\). Compare the resulting weights before rounding.
\end{enumerate}
Return the heaviest packing for the enclosing box at group \(1\) among the \(2\tau\) tables.
\end{procedure}

Choice~2 includes every guillotine cut on the global grid. Its child packings lie in disjoint boxes. In choice~3 the local algorithm returns disjoint rectangles and boxes, so replacing a box by a packing inside it preserves disjointness. Each unrounded candidate value is at most \(\mu(Q)\le\Gamma M\), which gives the stated upper bound \(J\) after rounding.

\begin{lemma}\label{le:price}
For every comparison in the third choice satisfying the hypotheses of Theorem~\ref{th:local}, with ordinary weight \(a>0\) and protected price \(p\) before rounding,
\begin{equation}\label{eq:pass}
                         V_j(Q)\ge(1-2\alpha)a+p .
\end{equation}
\end{lemma}
\begin{proof}
A comparison packing contains at most \(G\) candidates. Rounding down in units of \(\alpha m/G\) therefore costs at most \(\alpha m\) in total. Theorem~\ref{th:local} loses at most another \(\alpha a\) on the ordinary candidates and preserves the rounded price. Since \(a\ge m\), the two losses sum to at most \(2\alpha a\).
\end{proof}

For fixed \(\eps\), \(g\) and \(J\) are polynomial in \(1+\log n\), so the factor \(2^{O_{k,\alpha}(\log^5(g+J+2))}\) is polynomial in \(n\). The global grid, the tables and each candidate set have polynomial size. After clearing input denominators, each increment on a median line is an integer between zero and the corresponding input weight. Every point weight and stored price is at most the sum of the input weights. The exponents in the bucket and group definitions have magnitude \(O(D\tau)\), so the powers have polynomial bit length. We use input order for ties between rectangles and lexicographic order on coordinates and lists for all remaining ties.

\section{Two ways to cut the enclosing box}\label{sec:bands}

Fix an optimal packing and a trial whose omitted residue class costs at most \(\alpha\OPT\), as in Section~\ref{sec:groups}. Let \(\F_0\) be the members that remain after the weight cutoff and the omission. Thus \(w(\F_0)\ge(1-2\alpha)\OPT\). We use \(\F_0\) only to bound the table entries from below.

We recursively partition the enclosing box in two ways. In \(\HH\), each member of \(\F_0\) is retained, counted as a \emph{direct loss}, or removed by a horizontal cut in a specified box. Exchanging the axes gives \(\VV\), in which the last kind of cut is vertical. The subscripts indicate which cuts we count in Section~\ref{sec:count}. A rectangle is removed at most once in each partition.

\subsection{Choosing vertical cuts}\label{sec:probe}

The \emph{vertical rule} takes a box \(P\), a packing \(F\) in \(P\), a coordinate \(z\in X_P\) and a finite set of vertical lines called \emph{probes}. The probe at \(x\) is \emph{cheap} if
\begin{equation}\label{eq:test}
                  \sum_{R\in F:\,x\in X_R} w_R\le w(F)/L_0 .
\end{equation}
Include both walls of \(P\) as cheap probes. Cut at the nearest cheap probe at or to the left of \(z\) and at the nearest one at or to its right. If \(z\) itself is cheap, make just one cut. Omit cuts along walls. The members of \(F\) cut by these lines count as direct losses of total weight at most \(2w(F)/L_0\).

When the chosen probes are distinct, call the open box between them the \emph{middle box}. All its internal probes failed~\eqref{eq:test}. The next lemma concerns the original \(F\), including rectangles removed at the two cuts.

\begin{lemma}\label{le:windows}
The internal probes of the middle box can be partitioned into fewer than \(L_0\) consecutive runs. For each run there is a rectangle \(K\in F\) whose open projection \(X_K\) contains the closed span of the run.
\end{lemma}
\begin{proof}
At the leftmost unused probe, choose a rectangle meeting it with largest right endpoint. Take the run through the last probe this rectangle meets, then repeat. No rectangle meets two starting probes, since it cannot extend farther than the rectangle chosen at the first of them. Each starting probe meets weight strictly greater than \(w(F)/L_0\). Their number is therefore less than \(L_0\).
\end{proof}

The closed span of a run is its \emph{window}, and the rectangle chosen for it is its \emph{spanning rectangle}. A window can be a singleton.

\subsection{Large boxes}

A node consists of a box \(Q\), a group index \(j\) and the family \(F\) of rectangles that reached \(Q\) intact. At the root these are the enclosing box, group~1 and \(\F_0\). All members of \(F\) are current or lighter. If \(F\) is empty, the node is a leaf. If \(F\) has no current member, we advance to the next group without cutting.

Suppose \(F\) has a current member and \(\mu(Q)>\Gamma M\). On each axis we take the lower median of the designated interior coordinates of \(F\), counting repetitions. Thus at most half the coordinates are strictly on either side of the median.

We apply the vertical rule with all global grid lines in \(Q\) as probes and with \(z\) the median abscissa. Each rectangle contained in a side box has its designated abscissa strictly to that side of \(z\). If any rectangles survive in the middle box, we cut it horizontally at the median ordinate of \(F\) and remove the rectangles cut there. Each resulting box contains at most half of \(F\), since points on a cut are in neither open child. We continue at the same group in all these boxes.

Whenever we make this horizontal cut, the middle box has an internal probe at the designated abscissa of a surviving rectangle. Each rectangle removed by the cut weighs at most \(M<\mu(Q)/\Gamma\). These guillotine cuts all lie on the global grid.

\subsection{Small boxes}

Suppose \(\mu(Q)\le\Gamma M\) and \(Q\) contains \(h\ge1\) current members. We keep these members whole and cover lighter rectangles by reserved boxes. To apply Theorem~\ref{th:local}, the boxes and the current members must form a comparison packing in the sense of Section~\ref{sec:comparison}. A cut may pass through a current rectangle, but its pieces still represent a single ordinary candidate.

Start with \(P=Q\) and use the anchors and bands of \(Q\) throughout this construction. Each subsequent box \(P\) has a band \(Y_P\) as its vertical projection. Write \(F'_P\) for the surviving lighter members in \(P\). For each current rectangle \(K\) meeting \(P\), call \(K\cap P\) a \emph{fragment}. Apply the first applicable rule.
\begin{enumerate}
\item Stop if \(F'_P\) is empty. If \(P\) has no internal \(x\)-anchor or \(Y_P\) is a leaf, remove \(F'_P\) as a direct loss. Its weight is at most \(\lambda\) by~\eqref{eq:anchorgap}.
\item If \(P\) contains no fragment, reserve \(P\) as a protected candidate of the local instance and continue in it with the next group.
\item If a fragment spans the full height of \(P\), cut along its vertical sides and remove the strip it occupies. Continue in the boxes to its left and right. These cuts meet no lighter member or other fragment. Each new vertical wall now lies along a current rectangle, a property we use in Lemma~\ref{le:private}.
\item If some fragment spans the full width of \(P\), subdivide \(P\) horizontally into the children of \(Y_P\). Remove the lighter members cut by the new lines and continue in the children. For the count in Section~\ref{sec:count} we use the single window from the first to the last internal \(x\)-anchor. Its spanning rectangle is the current rectangle \(K\) giving this fragment.
\item Otherwise every current rectangle meeting \(P\) has an original corner strictly inside \(P\), since neither projection spans the corresponding interval of \(P\). Apply the vertical rule to \(F'_P\) with the internal \(x\)-anchors as probes. Use as \(z\) the lower median of the abscissae of all such corners, counting repetitions. Continue separately in the side boxes.

If a middle box contains surviving lighter members but no internal \(x\)-anchor, remove those members at direct cost at most \(\lambda\) by~\eqref{eq:anchorgap}. If it contains both, subdivide it horizontally into the children of its band. Remove the lighter members cut by these lines and continue in the children. Use the windows of Lemma~\ref{le:windows}.
\end{enumerate}

We call an application of rule~5 a \emph{median step}. All cuts use global grid coordinates (Figure~\ref{fig:bands}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.93cm,y=.85cm,font=\small]
 \begin{scope}
 \node[ink] at (3.70,4.53) {Cuts at cheap probes};
 \fill[teal!7] (1.64,.25) rectangle (5.75,4);
 \foreach \x in {.68,1.64,2.52,3.42,4.16,5.00,5.75,6.64}
    \draw[ink!40,densely dashed] (\x,.25)--(\x,4);
 \foreach \a/\b/\c/\d in {1.37/.65/3.69/1.38,3.15/2.68/5.36/3.36,3.87/1.65/6.03/2.24}
    \draw[teal,thick,fill=teal!11] (\a,\b) rectangle (\c,\d);
 \draw[ink,thick] (0,.25) rectangle (7.4,4);
 \foreach \x in {1.64,5.75} \draw[rust,line width=1pt] (\x,.10)--(\x,4.15);
 \draw[ink,thick,->] (3.82,-.28)--(3.82,.55);
 \node[ink,right] at (3.89,-.04) {\(z\)};
 \end{scope}
 \begin{scope}[xshift=8.36cm]
 \node[ink] at (3.7,4.53) {A small box after subdivision};
 \filldraw[ink,fill=ink!8,thick] (2.12,.58) rectangle (3.43,3.57);
 \filldraw[ink,fill=ink!8,thick] (5.18,1.69) rectangle (6.87,2.38);
 \foreach \a/\b/\c/\d/\n in {0/1.27/2.12/2.83/1,3.43/1.27/5/2.83/2,5/.25/7.4/1.27/3,5/2.83/7.4/4/4}{
   \draw[teal,fill=teal!8,thick] (\a,\b) rectangle (\c,\d);
   \node[teal] at ({(\a+\c)/2},{(\b+\d)/2}) {\(E_{\n}\)};
 }
 \draw[ink,thick] (0,.25) rectangle (7.4,4);
 \node[ink] at (2.775,2.05) {\(K\)};
 \node[ink] at (5.94,2.03) {\(K'\)};
 \draw[rust,line width=1pt] (5,.25)--(5,4);
 \end{scope}
\end{tikzpicture}
\caption{On the left the two cheap probes bound the middle box. Only three members of the packing are shown. Rectangles cut by either probe can still be spanning rectangles. On the right the vertical sides of the reserved boxes \(E_i\) are public or lie on a current rectangle that spans their height. The current rectangles \(K,K'\) stay whole.}
\label{fig:bands}
\end{figure}

\begin{lemma}\label{le:private}
The reserved boxes in a small \(Q\), together with the current rectangles, form a comparison packing for Theorem~\ref{th:local} with \(d=k\).
\end{lemma}
\begin{proof}
Each reserved box has internal anchors in both projections, a band as its vertical projection, and no current fragment. Distinct reserved boxes have disjoint interiors. Every vertical side is public or comes from a cut along a current rectangle spanning the entire height at the time of that cut. The same rectangle spans the height of every descendant retaining this side.

Suppose a reserved box \(E\) has a nonpublic right end. A current rectangle \(K\) starts there and spans \(Y_E\). Any other member to the right whose vertical projection overlaps \(Y_E\) must start at or beyond the right end of \(K\). The \(x\)-anchor inside \(X_K\) separates that start from the right end of \(E\), so they cannot round to the same coordinate. Since a vertical side contact requires overlapping original vertical projections, only \(K\) can touch the block of \(E\) on this side.

At a public right end \(i\), the rounded coordinate is \(i-1/4\), whereas every rounded start has fractional part \(1/4\) or \(1/2\). This rules out contact there. The argument on the left is symmetric. Both \(y\)-endpoints of \(E\) are public, ruling out horizontal side contacts and point contacts. Thus no two protected blocks touch, and each meets at most two ordinary blocks.
\end{proof}

\subsection{Counting the pieces of a small box}

\begin{lemma}\label{le:pieces}
In a small box with \(h\) current members, the construction generates at most \(hL_0\) boxes, including the intermediate middle boxes. Each branch has at most \(2D\) median steps before the group changes.
\end{lemma}
\begin{proof}
At a median step, a branch that continues either descends to a child band or retains at most half the original corners strictly inside the box. A corner on a cut belongs to neither child. The number of interior corners never increases and is positive at every median step. Hence a branch has at most \(k+1+\log_2(4h)\le 2D\) median steps, since \(k\le D\) and \(1+\log_2(4h)\le D\) by \(h\le n\) and the definition of \(D\).

We count the vertical part of a median step and the horizontal subdivision of its middle box separately. A branch has at most \(k\) horizontal subdivisions in all. Start with \(t=3D\) and decrease \(t\) by one at each median step and each horizontal subdivision. Removing a full-height strip leaves \(t\) unchanged.

For each current rectangle meeting \(P\), count its original \(x\)-endpoints strictly inside \(X_P\) and its original \(y\)-endpoints strictly inside \(Y_P\). Let \(s_x,s_y\) be the respective sums, and let \(c\) count the original corners strictly inside \(P\). Give \(P\) the budget
\[
                         1+2s_x+Dt(s_y+8Dc).
\]
A leaf has budget at least one. At every other box, the sum of the child budgets is at most the parent budget minus one. In all three cases a corner belongs to at most one child.

\emph{Removing a full-height strip.}
There are at most two children. A lighter rectangle remains, so the strip cannot fill \(P\). Removing it reduces the total \(x\)-count by at least one. No other fragment meets both children, so their \(y\)-counts sum to at most \(s_y\).

\emph{A horizontal subdivision.}
No fragment spans the full height. At least one fragment is present, since even in a middle box from rule~5 the median corner is still inside. Thus \(s_y\ge1\) and \(s_x\le c\). The \(y\)-counts sum to at most \(s_y\), and the \(x\)-counts to at most \(Ds_x\). Decreasing \(t\) saves \(Ds_y+8D^2c\), enough for at most \(D\) child constants and the entire \(2Ds_x\) term.

\emph{A median step.}
There are at most three children, including the middle box. The \(x\)-counts sum to at most \(s_x\), but the \(y\)-counts can sum to \(3s_y\). Since no fragment spans the full width, \(s_y\le c\) and \(c\ge1\). The extra cost from the \(y\)-counts is at most \(2Dts_y\le6D^2c\). Decreasing \(t\) saves \(8D^2c\) in the corner term alone, enough also for the three child constants.

The root has \(s_x,s_y\le2h\) and \(c\le4h\). Its budget is at most
\[
           1+4h+3D^2(2h+32Dh)\le128hD^3\le hL_0.\qedhere
\]
\end{proof}

\section{Where the two partitions lose the same rectangle}\label{sec:count}

Let \(\mathcal H\) consist of the boxes in which \(\HH\) makes horizontal cuts. A middle box of Section~\ref{sec:bands} in the large-box case has one such cut. A box subdivided in rule~4 or~5 has fewer than \(D\), since a band has at most \(D\) children. Call these cuts the \emph{supports} of the box. Define \(\mathcal V\) by exchanging the axes.

A support of \(P\in\mathcal H\) cuts only rectangles of weight at most \(\ell_P\), where
\[
 \ell_P=
 \begin{cases}
 \mu(Q)/\Gamma &\text{if \(P\) is the middle box of a large box \(Q\),}\\
 \lambda_j &\text{if \(P\) is generated in a small box for group \(j\).}
 \end{cases}
\]
In the second case we count only lighter rectangles, since the current rectangles remain whole.

For \(P\in\mathcal H\), consider the windows defined in Section~\ref{sec:bands}. Call the open intervals between consecutive windows and the two intervals out to the walls of \(P\) the \emph{window gaps}. There are at most \(2L_0\) window gaps. We use the following properties.
\begin{enumerate}
\item Each window has a spanning rectangle \(K\in\F_0\). Its open projection \(X_K\) contains the window, and \(Y_K\) meets \(Y_P\). A full-width fragment has this property by construction. For a middle box the spanning rectangle comes from the family before the vertical cuts, so it may extend beyond either wall of \(P\).
\item The rectangles cut at \(P\) whose horizontal projections lie entirely in any one window gap have total weight at most \(\ell_P\). In a large box there are none, since the probes include all designated interior abscissae. In a small box each window gap lies within one anchor gap, so~\eqref{eq:anchorgap} applies.
\item Any point is in at most \(L_0\) open boxes of \(\mathcal H\). A point follows at most one branch. Every large-box step at least halves the number of remaining rectangles, and each horizontal subdivision of a small box descends one band. Thus the count is at most \(1+\log_2 n + Dk \le L_0\).
\end{enumerate}
The same three facts hold for \(\mathcal V\) with the axes exchanged.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.94cm,y=.91cm,font=\small]
 \begin{scope}
 \node[ink] at (3.72,4.18) {Windows and window gaps};
 \draw[ink,thin] (0,.45) rectangle (7.46,3.68);
 \foreach \a/\b in {0/.73,2.42/3.42,5.06/6.31,6.31/7.46}
   \fill[rust!10] (\a,.46) rectangle (\b,3.67);
 \foreach \x in {.73,1.58,2.42,3.42,4.21,5.06,6.31} {
    \draw[ink!45,densely dashed] (\x,.62)--(\x,3.46);
    \fill[ink] (\x,.84) circle (1.8pt);
 }
 \draw[teal,line width=1.5pt] (.73,.84)--(2.42,.84) (3.42,.84)--(5.06,.84);
 \fill[teal] (6.31,.84) circle (2.15pt);
 \foreach \a/\b/\y/\name in {.31/2.94/2.55/{K_1},2.73/5.69/1.61/{K_2},5.81/7.09/2.58/{K_3}}{
    \draw[teal,thick,fill=teal!8] (\a,\y-.26) rectangle (\b,\y+.26);
    \node[teal] at ({(\a+\b)/2},\y) {\(\name\)};
 }
 \node[rust] at (3.73,.04) {Shading marks the window gaps};
 \end{scope}
 \begin{scope}[xshift=8.27cm]
 \node[ink] at (3.77,4.18) {Two crossing supports};
 \draw[ink,line width=.65pt] (.12,1.08) rectangle (7.42,2.98);
 \draw[ink,line width=.65pt] (2.62,.12) rectangle (4.92,3.8);
 \draw[teal,thick,fill=teal!13] (.95,1.81) rectangle (6.62,2.34);
 \draw[rust,thick,fill=rust!12] (3.42,.38) rectangle (4.1,3.52);
 \fill[ink!75] (3.43,1.82) rectangle (4.09,2.33);
 \node[ink] at (.44,2.64) {\(P\)};
 \node[ink] at (2.31,3.46) {\(B\)};
 \node[teal] at (1.53,2.08) {\(K_P\)};
 \node[rust,font=\footnotesize] at (3.76,.83) {\(K_B\)};
 \draw[teal,line width=1.15pt,|-|] (1.59,1.38)--(5.95,1.38);
 \draw[rust,line width=1.15pt,|-|] (4.47,.69)--(4.47,3.33);
 \end{scope}
\end{tikzpicture}
\caption{Each window lies inside the horizontal projection of its spanning rectangle. The last window is a singleton. On the right the horizontal window contains \(X_B\), and the vertical window contains \(Y_P\). The two spanning rectangles would overlap in the dark region.}
\label{fig:count}
\end{figure}

\begin{lemma}\label{le:double}
The rectangles cut at supports in both partitions have total weight at most
\begin{equation}\label{eq:double}
              8L_0^4\left(\sum_{P\in\mathcal H}\ell_P+
                              \sum_{B\in\mathcal V}\ell_B\right).
\end{equation}
\end{lemma}
\begin{proof}
Consider a rectangle \(R\) removed by a horizontal support at \(y\) in \(P\in\mathcal H\) and a vertical support at \(x\) in \(B\in\mathcal V\). Then \(R\subseteq P\cap B\) and \((x,y)\in R\). Since \(\F_0\) is a packing, each point lies in at most one member. We count two sets of rectangles at \(P\) and apply the same counts with the axes exchanged at \(B\).

\emph{Window gaps.}
Count \(R\) at \(P\) if \(x\) lies in the closure of a window gap. For one gap, rectangles projecting entirely into it weigh at most \(\ell_P\). Every other rectangle in this count contains one of at most \(2D\) points \((u,y')\), where \(u\) is an endpoint of the gap and \(y'\) is a support of \(P\). Each such point accounts for weight at most \(\ell_P\). Summing over the gaps gives at most \(2L_0(1+2D)\ell_P\).

\emph{Window endpoints.}
Count \(R\) at \(P\) if \((u,y)\in B\) for an endpoint \(u\) of a window of \(P\). There are at most \(2L_0\) choices of \(u\), at most \(D\) choices of \(y\), at most \(L_0\) boxes \(B\) containing \((u,y)\) and at most \(D\) supports \(x\) of each \(B\). Each choice gives a point \((x,y)\) in at most one \(R\), so this adds at most \(2L_0^2D^2\ell_P\).

\emph{Remaining rectangles.}
Suppose neither count at either box includes \(R\). Then \(x\) lies inside a window of \(P\). The whole of \(X_B\) lies in that window, since otherwise \(B\) would contain one of its endpoints at height \(y\). Likewise \(Y_P\) lies in a window of \(B\). For the respective spanning rectangles \(K_P,K_B\),
\[
 X_B\subsetneq X_{K_P},\quad Y_{K_P}\cap Y_P\ne\varnothing,\qquad
 Y_P\subsetneq Y_{K_B},\quad X_{K_B}\cap X_B\ne\varnothing .
\]
Both inclusions are strict because the open projections contain the closed windows. Hence \(K_P\) and \(K_B\) meet, as in Figure~\ref{fig:count}. They belong to \(\F_0\), so they must be the same rectangle \(K\). But then \(R\subseteq X_B\times Y_P\subsetneq K\), giving distinct overlapping members of \(\F_0\). Thus the two counts suffice. At \(P\) their sum is at most \(8L_0^4\ell_P\), and summing over both families proves~\eqref{eq:double}.
\end{proof}

\section{Weight retained by the dynamic program}\label{sec:account}

Write \(S_{\HH}\) and \(S_{\VV}\) for the members of \(\F_0\) retained by the respective partitions. It suffices to bound the weight of rectangles absent from both sets.

\begin{lemma}\label{le:union}
The two sets satisfy
\begin{equation}\label{eq:union}
                  w(S_{\HH})+w(S_{\VV})\ge(1-3\alpha)\OPT .
\end{equation}
\end{lemma}
\begin{proof}
In either partition each large-box step halves the number of remaining rectangles on a branch. Hence there are at most \(1+\log_2 n\le D\) such steps, excluding skipped groups. Within a single small-box construction Lemma~\ref{le:pieces} gives at most \(2D\) median steps per branch. As there are at most \(D\) groups, each member of \(\F_0\) participates in at most \(3D^2\) applications of the vertical rule. By~\eqref{eq:test} the cheap cuts in one partition cost at most \(6D^2\OPT/L_0\).

Large boxes \(Q\) with the same number of large-box ancestors are pairwise disjoint. Thus the sum of their bounds \(\mu(Q)/\Gamma\), over all large boxes, is at most \(D^2\OPT/\Gamma\) by~\eqref{eq:measure}.

For a small box \(Q\) in group \(j=j(Q)\), let \(h_Q\) be the number of current members. Assign the bound \(\lambda_j=m_j/\Gamma\) to every generated box, including those omitted for lack of an anchor. This bounds both the sum of the support bounds and the cost of the omissions. By Lemma~\ref{le:pieces} the contribution is at most \(h_Q L_0 m_j/\Gamma\). A rectangle kept as current in one small box is never current in another, and each weighs more than \(m_{j(Q)}\). Hence \(\sum_Q h_Qm_{j(Q)}\le\OPT\).

Since \(D^2\le L_0\), the support bounds in the two partitions sum to at most \(4L_0\OPT/\Gamma\). Adding the costs of cheap cuts, omissions in small boxes and double cuts (Lemma~\ref{le:double}), in that order, gives
\[
      \left(\frac{12D^2}{L_0}+\frac{2L_0}{\Gamma}
                    +\frac{32L_0^5}{\Gamma}\right)\OPT
       \le \alpha\OPT.
\]
Indeed, the coefficient is \(12/D^2+2/D^{28}+32/D^{12}\le 46/D\le\alpha\). This counts every member of \(\F_0\) absent from both sets. Subtracting from \(w(\F_0)\ge(1-2\alpha)\OPT\) gives~\eqref{eq:union}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:goal} assuming Theorem~\ref{th:local}]
Consider either partition. At each node for group \(j\) in \(Q\), the table entry \(V_j(Q)\) is at least \(1-2\alpha\) times the weight finally retained below this node. We prove this by induction from the leaves. Empty nodes give zero, and absent groups use the first table choice. A large box has at most four disjoint children. The second choice gives at least the sum of their bounds.

In a small box the current rectangles of weight \(a>0\) and the reserved boxes form a comparison packing by Lemma~\ref{le:private}. By induction the sum \(p\) of their prices is at least \(1-2\alpha\) times the retained weight of lighter rectangles. Lemma~\ref{le:price} gives \(V_j(Q)\ge(1-2\alpha)a+p\), proving the induction step.

The best trial returns weight at least
\[
 (1-2\alpha)\max\{w(S_{\HH}),w(S_{\VV})\}
 \ge \tfrac12(1-2\alpha)(1-3\alpha)\OPT
 \ge \OPT/(2+\eps)
\]
by~\eqref{eq:union} and \((1-2\alpha)(1-3\alpha)\ge 1-5\alpha\ge 2/(2+\eps)\).
\end{proof}

\section{The algorithm on a short list}\label{sec:prsep}

A packing in Theorem~\ref{th:local} has at most \(G\) members, yet all \(n_Q\) candidates could have the same block. We first give an algorithm with running time quasi-polynomial in the length \(u\) of its candidate list. We will use it only on lists of length polynomial in \(g+J+2\).

To obtain such a list, we first remove a small fraction of ordinary weight so that the contact graph has bounded treedepth (Lemma~\ref{le:delete}). The blocks exposed to the exterior then split into clusters of bounded size, each meeting its parent through a single block (Lemma~\ref{le:bags}). Enclosed regions, called cavities, give smaller instances. Section~\ref{sec:library} uses solutions for the cavities to select representative placements for the exposed blocks, and Section~\ref{sec:runs} combines the layers.

The \emph{totals} of a packing are its ordinary weight and protected price, in that order. We compare pairs of totals coordinatewise.

\begin{lemma}\label{le:small}
Consider a list of \(u\) candidates of total encoding length \(\mathcal L\), with integer values in \([0,J]\). Suppose the vertical projections of the protected candidates are laminar of height at most \(d\). For \(0<\theta<1/2\), in time
\[
      2^{O_d(\log^4(u+2)/\theta)}\poly(u+J+\mathcal L)
\]
one can return a list of packings such that for every packing of candidates from the input list with totals \((a,p)\), some output packing has totals at least \(((1-\theta)a,p)\). This holds without any restriction on block contacts.
\end{lemma}

We follow the separator method of Adamaszek and Wiese~\cite{aw}. Fix a packing, the \emph{target}, whose totals we wish to preserve. We cannot afford any loss of protected price, so we first enclose the protected candidates in a few containers that the separator will leave intact.

\begin{lemma}\label{le:containers}
Let \(S\) and \(\PP\) together form a packing in a box. If the vertical projections of \(\PP\) are laminar of height at most \(d\), then \(O_d(|S|+1)\) pairwise disjoint open rectangular containers suffice to cover \(\PP\), with each member in one container and every container disjoint from \(S\). Their sides use only input endpoints or the walls of the box.
\end{lemma}
\begin{proof}
Initially the obstacles are the rectangles of \(S\). At the end of each round, add the new containers to the obstacles and remove the members of \(\PP\) they cover. Suppose there are \(r\) obstacles at the start of a round. Cut the box into horizontal \emph{slabs} at the endpoints of the maximal remaining vertical intervals of \(\PP\), including the intervening slabs. By laminarity no remaining member of \(\PP\) crosses a cut.

In each slab the obstacles spanning its height divide the remaining space into rectangular \emph{corridors}. We group identical corridors in consecutive slabs into runs. Each obstacle spans a consecutive sequence of slabs, and at most three corridors change where it starts or stops spanning. In a sweep from bottom to top, remove departing obstacles before inserting new ones at the same height. Thus there are \(O(r+1)\) runs.

Call an obstacle \emph{partial} in a slab if it meets the slab without spanning it. Such an obstacle lies horizontally in one corridor. Isolate each corridor meeting a partial obstacle from the rest of its run. Each partial incidence uses a vertical endpoint strictly inside the slab, so there are at most \(2r\) incidences, each splitting a run into at most two remaining runs. Every uninterrupted run gives one rectangular container, including the intervening levels. An open obstacle cannot meet only an intervening level.

In each isolated corridor project the partial obstacles onto the horizontal axis. In each uncovered interval take the smallest enclosing rectangle of the members of \(\PP\) spanning the slab there, if any. This hull avoids the obstacles. Any other member of \(\PP\) meeting the hull lies wholly inside it, since the two extreme members of the hull span the slab. We include these members in the same container (Figure~\ref{fig:slabs}a). A corridor with \(b\) partial obstacles yields at most \(b+1\) hulls, hence \(O(r)\) in all.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.785cm,y=.735cm,font=\small,
    stone/.style={fill=black!20,draw=black!65,line width=.58pt},
    kept/.style={draw=teal,fill=teal!21,line width=.65pt},
    boxedge/.style={draw=ink,line width=.61pt},
    cut/.style={ink!70,densely dashed,line width=.52pt}]
  \fill[teal!5] (0,0) rectangle (2.8,5);
  \fill[rust!6] (3.65,1.25) rectangle (9,3.75);
  \fill[rust!15] (6.85,1.25) rectangle (7.85,3.75);
  \foreach \y in {1.25,3.75}\draw[cut] (0,\y)--(9,\y);
  \path[stone] (2.8,0) rectangle (3.65,5) (6.85,2) rectangle (7.85,3);
  \foreach \x/\y/\a/\b in {.42/0/1.07/1.25,1.5/3.75/2.25/5,
    7.4/0/8.25/1.25,4.28/3.75/5.02/5,4.29/1.25/4.82/3.75,
    5.83/1.25/6.24/3.75,5.12/2/5.52/3}
    \path[kept] (\x,\y) rectangle (\a,\b);
  \draw[rust,line width=1pt] (4.29,1.25) rectangle (6.24,3.75);
  \node[ink] at (1.4,2.50) {Run};
  \node at (3.225,2.5) {\(T\)};
  \node at (7.35,2.5) {\(P\)};
  \draw[boxedge] (0,0) rectangle (9,5);
  \node at (4.5,-.51) {(a) A slab with a partial obstacle};
  \begin{scope}[xshift=8.08cm]
    \fill[teal!9] (0,0) rectangle (2.8,5)
      (3.65,0) rectangle (9,1.25)
      (3.65,3.75) rectangle (9,5)
      (4.29,1.25) rectangle (6.24,3.75);
    \path[stone] (6.85,2) rectangle (7.85,3);
    \path[draw=rust,fill=rust!15,line width=.9pt] (2.8,0) rectangle (3.65,5);
    \path[pattern=north east lines,pattern color=rust!47] (2.8,0) rectangle (3.65,5);
    \draw[boxedge] (3.65,1.25)--(9,1.25) (3.65,3.75)--(9,3.75)
      (4.29,1.25) rectangle (6.24,3.75) (6.24,2)--(9,2) (6.24,3)--(9,3);
    \node[ink,align=center] at (1.4,2.5) {One\\container};
    \node[ink] at (5.265,2.5) {Hull};
    \node[rust,fill=rust!14,inner sep=1.5pt] at (3.225,2.5) {\(T\)};
    \node at (7.35,2.5) {\(P\)};
    \draw[boxedge] (0,0) rectangle (9,5);
    \node at (4.5,-.51) {(b) Tiles and a separator};
  \end{scope}
\end{tikzpicture}
\caption{The gray obstacles \(T,P\) belong to the sample. In (a) the corridor to the left of \(T\) stays the same in all three slabs. On the right, the projection of \(P\) splits the middle corridor. The outlined hull of two protected rectangles spanning the slab also covers the smaller one between them. In (b) the containers and sample rectangles are tiles in the second sweep. Removing the hatched tile \(T\) separates the two sides.}
\label{fig:slabs}
\end{figure}

The round adds \(O(r+1)\) containers and covers all members with maximal remaining vertical intervals. It therefore reduces the laminar height by at least one when \(\PP\) is nonempty. There are at most \(d\) rounds, each increasing the number of obstacles plus one by at most a constant factor. The corridors and hulls use only existing side coordinates.
\end{proof}

\begin{lemma}[Balanced partition]\label{le:sep}
Consider a target packing in Lemma~\ref{le:small} with \(s\ge2\) ordinary members of total weight \(a>0\). For every integer \(q\ge2\), there are \(O_d(\sqrt{q\log(u+2)})\) open boxes on the grid of candidate endpoints and box walls with the following property. Discard each candidate that meets one of these boxes without lying inside it. Then
\begin{enumerate}
\item all protected members of the target survive, and the discarded ordinary members of the target have total weight \(O_d(a\sqrt{\log(u+2)/q})\),
\item each connected component of the intersection graph of \emph{all} surviving candidates contains at most \(2s/3\) ordinary members of the target.
\end{enumerate}
\end{lemma}

\begin{proof}
We choose a sample \(S\) of ordinary target members so that every open grid box disjoint from \(S\) meets at most \(s/q\) ordinary target members of total weight at most \(a/q\).

There are \(O((u+2)^4)\) open grid boxes. First consider those meeting more than \(s/q\) ordinary target members. If \(r\) such boxes remain, averaging over the \(s\) members gives one meeting at least \(r/q\) of the boxes. After at most \(q\) choices the number of boxes halves, since until half have been met each choice removes at least \(r/(2q)\) of the original \(r\) boxes. Repeat the argument for boxes meeting ordinary weight greater than \(a/q\), now averaging with weights \(w_R/a\). The union \(S\) of the two samples has size \(O(q\log(u+2))\).

Apply Lemma~\ref{le:containers} to \(S\) and the protected target members. With the sample and the containers as obstacles repeat the sweep, this time cutting at every obstacle endpoint. There are no partial obstacles. The obstacles and the uninterrupted corridors form \(O_d(q\log(u+2))\) open rectangular \emph{tiles} covering the box apart from their boundaries (Figure~\ref{fig:slabs}b). Each protected target member lies in a single tile.

Assign each ordinary target member to any tile it meets. Each member of \(S\) forms a tile by itself, called a sampled tile. It meets no other target member. Every other tile is disjoint from \(S\), so it meets at most \(s/q\) ordinary target members of total weight at most \(a/q\).

Join tiles sharing a boundary segment of positive length. The graph is planar since its edges can be drawn between tile centers through their common sides. Give each tile weight equal to the number of ordinary members assigned to it divided by \(s\). By the separator theorem of Lipton and Tarjan~\cite[Theorem~4]{lt}, we can select \(O_d(\sqrt{q\log(u+2)})\) tiles whose removal leaves components of weight at most \(2/3\). Use the selected tiles as our boxes. Each selected sampled tile discards no target member, and every other selected tile discards ordinary weight at most \(a/q\). All protected target members survive. This proves the first assertion.

Suppose a surviving candidate \(R\) meets a selected tile. Then \(R\) lies inside this tile, so every surviving candidate meeting \(R\) also meets the tile and lies inside it. By induction the whole component of \(R\) lies in the tile, which receives at most \(\max\{1,s/q\}\le 2s/3\) ordinary target members.

Otherwise the union of the candidates of a component is an open connected set avoiding the selected tiles. Take two points in this union interior to any two tiles it meets. A polygonal path between the points within the union can avoid subdivision vertices and cross edges transversely. Consecutive tiles along the path share a side segment of positive length, so all ordinary target members in the component are assigned to one component of the remaining tile graph. Its weight is at most \(2/3\), proving the second assertion.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{le:small}]
Discard candidates of value zero, which leaves the target totals unchanged. For the whole recursion fix the original list size \(u\), the grid of endpoints and walls,
\[
 \nu=2+\ceil{\log_{3/2}(u+2)}
 \quad\text{and}\quad
 q=\ceil{C_d\nu^2\log(u+2)/\theta^2},
\]
where \(C_d\) is sufficiently large for the loss in Lemma~\ref{le:sep} to be at most \(\theta a/\nu\). Start at depth zero.

\begin{procedure}{Pack a list of candidates at depth \(i\)}\label{alg:short}
\begin{enumerate}
\item Try each choice of zero or one ordinary candidate. Add a maximum-price packing of protected candidates disjoint from the choice.
\item If \(i<\nu\), enumerate sets of grid boxes up to the size bound in Lemma~\ref{le:sep}, adding one box at a time. For each set, discard every candidate meeting one of its boxes without lying inside it. Recurse at depth \(i+1\) on each component of the remaining intersection graph. Combine the returned packings by adding their totals, keeping one packing per pair after each component.
\item Across all choices, return one packing per attained pair of totals in \([0,uJ]^2\).
\end{enumerate}
\end{procedure}

For step~1, every packing of protected candidates is guillotine separable. Horizontal cuts separate the maximal vertical intervals. Inside each such interval, vertical cuts isolate the members spanning its height. All other members lie in the remaining strips, where we recurse on proper vertical subintervals. The ordinary guillotine program therefore finds a maximum-price packing over the \(O((u+2)^4)\) grid boxes. For each box try the empty packing, every protected singleton inside it and the \(O(u+1)\) internal grid cuts.

Step~1 suffices for any target with at most one ordinary member. Otherwise Lemma~\ref{le:sep} gives a choice in step~2 losing at most a \(\theta/\nu\) fraction of the current ordinary weight and no protected price. Each child has at most two thirds as many ordinary target members as its parent. By depth \(\nu\), step~1 therefore suffices in every child. Candidates in different components are disjoint, so we can add their totals. Summing the losses over the depths gives the desired guarantee.

Each call has at most \(u\) subcalls per trial and at most
\[
  (u+2)^{O_d(\sqrt{q\log(u+2)})}
  = 2^{O_d(\nu\log^2(u+2)/\theta)}
\]
trials. The work of combining answers is polynomial in \(u+J+\mathcal L\), since each list has at most \((uJ+1)^2\) pairs. The depth bound \(\nu=O(\log(u+2))\) gives the running time in the lemma.
\end{proof}

\section{Reducing the contact graph}\label{sec:fragile}

We show that deleting ordinary candidates of small total weight from a comparison packing leaves a contact graph of bounded treedepth, while keeping every protected candidate (Lemma~\ref{le:delete}).

A graph has \emph{treedepth} at most \(t\) if its vertices form a rooted forest of height at most \(t\) in which the ends of each edge are comparable by ancestry. Height counts vertices. Equivalently, one can give the vertices ranks in \(0,\ldots,t-1\) so that every nonempty connected set has a unique vertex of minimum rank. Depths in the forest give such ranks, since vertices in different branches can be connected only through an ancestor. Conversely, make the minimum-rank vertex of each component its root, remove it and recurse.

A \emph{tree decomposition} consists of bags of vertices indexed by a tree. The bags containing any given vertex form a nonempty subtree, and each edge has both ends in some bag. The treewidth is the minimum, over all such decompositions, of the largest bag size minus one. A \emph{layering} assigns nonnegative integer levels differing by at most one across every edge. For a decomposition and a layering, their \emph{layered width} is the largest number of vertices of one level in a single bag.

\begin{lemma}\label{le:layered}
The contact graph of interior-disjoint rectangular blocks has a decomposition and layering of layered width at most \(48\).
\end{lemma}
\begin{proof}
We place a site at each point contact, using a single site for coincident contacts. For each positive-length contact we choose a distinct site in its relative interior away from corners. We join each site by straight segments to the centers of the blocks containing it. These edges give a plane graph, since each spoke except its site lies in the interior of its own block. At most four centers are incident with a site.

By Dujmovi\'c, Morin and Wood~\cite[Theorem~12]{dmw}, this plane graph has a tree decomposition and layering of layered width at most three. In each bag replace every site by its neighboring centers. For each center the added subtrees of bags all meet its original subtree, since each corresponding site is adjacent to the center. The new bags therefore form a tree decomposition of the contact graph.

Pair consecutive levels, since centers in contact previously differed by at most two levels. The entries of a new level can come only from the two paired levels and their immediate neighbors. Each of these four old levels has at most three vertices per bag, each contributing at most four centers. This gives \(4\cdot3\cdot4=48\).
\end{proof}

\paragraph{Weighted deletion.}
For every \(w\) and \(\gamma>0\) there is a bound \(T(w,\gamma)\) with the following property. In any graph with nonnegative vertex weights and a decomposition and layering of layered width at most \(w\), we can delete at most a \(\gamma\) fraction of the weight and leave treedepth at most \(T(w,\gamma)\).

To see this, delete a lightest residue class of levels modulo \(\ceil{2/\gamma}\), losing at most a \(\gamma/2\) fraction of the weight. Every remaining component occupies fewer than \(\ceil{2/\gamma}\) consecutive levels, so restricting the bags gives treewidth at most \(w\ceil{2/\gamma}\). For bounded treewidth, Dvo\v r\'ak and Sereni~\cite[Theorem~31]{ds} give a distribution of deletions that leaves bounded treedepth and deletes each vertex with probability at most \(1/\ceil{2/\gamma}\). The expected additional loss is at most a \(\gamma/2\) fraction of the remaining weight, so some deletion has the required bound.

\begin{lemma}\label{le:delete}
For each \(\sigma>0\) there is \(t=t(\sigma)\) such that every comparison packing of ordinary weight \(a\) in Theorem~\ref{th:local} has a subpacking containing every protected candidate, of ordinary weight at least \((1-\sigma)a\), whose contact graph has treedepth at most \(t\).
\end{lemma}
\begin{proof}
Form a graph \(H\) on the ordinary blocks by deleting each protected vertex and joining its two neighbors if it has two. By Section~\ref{sec:comparison}, protected blocks have no protected neighbors and at most two ordinary neighbors each.

Replace each protected vertex in the bags of Lemma~\ref{le:layered} by its ordinary neighbors. Each new edge of \(H\) has both ends in a bag. The added bags for each neighbor meet its original subtree, so we have a tree decomposition of \(H\). Pair consecutive levels, since the new edges have ends at most two levels apart. As in Lemma~\ref{le:layered}, a new level draws from at most four old levels. Each old entry contributes at most two vertices, giving layered width at most \(4\cdot48\cdot2=8\cdot48\).

Apply weighted deletion to \(H\) with \(\gamma=\sigma\). Retain the ranks of the surviving ordinary vertices and assign all protected vertices one common larger rank. In a connected set of the resulting contact graph, the ordinary vertices, if present, are connected in the remaining graph \(H\). Each path through a protected vertex can use the edge between its two ordinary neighbors instead. Thus the minimum rank is unique. A connected set consisting only of protected vertices is a singleton. We may therefore take \(t=T(8\cdot48,\sigma)+1\).
\end{proof}

The algorithm uses only the number \(t(\sigma)\). The deletion and the decomposition are used in the analysis.

\section{Exposed blocks and the regions they enclose}\label{sec:geo}

Throughout this section the blocks have pairwise disjoint interiors, as in a packing. Multiply their coordinates by four and draw them on a board of unit grid cells with an empty border of width one. Two cells are \emph{neighbors} if they share a side or a corner. Blocks in a packing occupy disjoint sets of cells. Two blocks touch exactly when they contain neighboring cells.

For a family \(Z\) of blocks a \emph{face} is a component of the unoccupied cells, using only steps across a common side. The face containing the border is the \emph{exterior} of \(Z\), and the other faces are its \emph{cavities}. A block is \emph{exposed} if one of its cells neighbors the exterior. We call \(Z\) exposed if all its blocks are exposed. Deleting blocks can only enlarge the exterior, so every subfamily of an exposed family is exposed. The \emph{frame} of a cavity consists of the blocks neighboring it.

Neighbors in different faces must be diagonally opposite at a grid vertex. The other two cells there must be occupied, since otherwise the faces would connect by side steps. They belong to different blocks, since a rectangle containing both would contain all four cells. Each of these blocks has a corner at that vertex. We call this configuration a \emph{pinch}.

\subsection{Cavities under a split}

\begin{lemma}[Splitting at one block]\label{le:split}
Suppose an exposed family is the union of subfamilies \(X\) and \(Y\) that share at most one block \(A\), and no block of \(X\setminus Y\) touches a block of \(Y\setminus X\). The cavities of the union are precisely those of \(X\) and those of \(Y\), each occurring once and keeping its frame. Cavities sharing a grid vertex belong to the same part.
\end{lemma}
\begin{proof}
A block \(B\in Y\setminus X\) lies in one face of \(X\), since its cells are connected by side steps. By exposure \(B\) neighbors the exterior of \(X\). If \(B\) lay in a cavity of \(X\), a pinch would make it touch two blocks of \(X\), although it can touch only \(A\). Thus \(B\) lies in the exterior of \(X\). The same pinch argument shows that \(B\) cannot neighbor a cavity of \(X\). By symmetry all old cavities of \(X\) and \(Y\) persist with their frames. A cavity cannot occur on both lists. Its frame contains at least two blocks, as one sees by going left and right from any cell of the cavity.

To check that no new cavity appears, let \(c(Z)\) be the number of connected components of a block union \(Z\) and \(h(Z)\) its number of cavities. On the unit grid let \(\chi(Z)\) count the vertices minus the edges plus the two-dimensional cells contained in \(Z\). Then
\[
                        \chi(Z)=c(Z)-h(Z).
\]
The occupied vertices and edges form a plane graph with \(c(Z)\) components, since filling a cell joins no distinct components. The regions of this graph are the occupied open cells and the \(1+h(Z)\) faces of \(Z\). Euler's formula gives the identity. If \(\delta=1\) when a block is shared and \(\delta=0\) otherwise, then
\[
 \chi(X\cup Y)=\chi(X)+\chi(Y)-\delta,\qquad
 c(X\cup Y)=c(X)+c(Y)-\delta.
\]
The first equality follows by counting grid vertices, edges and cells, since a single block has Euler characteristic one. The second holds because the shared block, if present, joins exactly one component of each part. Subtraction gives \(h(X\cup Y)=h(X)+h(Y)\), so no new cavity appears. Finally, cavities sharing a grid vertex have two blocks of a pinch in both frames. They must belong to the same part.
\end{proof}

\subsection{Components touching several sides}

We will distinguish a few blocks and examine how the components left after their removal meet them. Disjointness of the following unions includes their boundaries.

\begin{lemma}\label{le:att}
Distinguish \(m\ge1\) blocks of an exposed family. Let \(U_1,\ldots,U_r\) be connected unions of the other blocks, pairwise disjoint as closed sets. At most \(12m\) of these unions contain a distinguished corner or touch two distinct distinguished sides. Sides of different blocks count as distinct.
\end{lemma}
\begin{proof}
Each distinguished corner belongs to at most one union, accounting for at most \(4m\) unions. Among the rest let \(z\) be the number touching at least two distinguished sides. Form a bipartite graph whose first class consists of these \(z\) unions and whose second class consists of the \(4m\) distinguished sides and one exterior vertex. Join each union to every side it touches and to the exterior vertex.

To draw the graph, divide each distinguished block into four triangles by joining its center to its corners. In the triangle for a side, draw segments from an interior point to one contact point per incident union. These contacts avoid distinguished corners. In the exterior, join centers of cells across common sides. This gives a connected plane graph. For each union extend an edge from an exterior cell center to a point of the union on the cell boundary, using a corner if necessary. Subdivide any crossings within this exterior network, then contract the network to the exterior vertex, leaving the last edge to each union. Within each union connect the incidence points by a finite tree and contract that tree. The unions are disjoint, and contracting connected subgraphs preserves planarity.

The resulting simple planar bipartite graph has \(z+4m+1\) vertices and at least \(3z\) edges. Hence \(3z\le2(z+4m+1)-4\), giving \(z\le8m\). Including the unions containing a corner gives at most \(12m\).
\end{proof}

\begin{lemma}\label{le:wrap}
Let \(A\) be a distinguished block. Consider pairwise disjoint connected unions \(D_i\) as in Lemma~\ref{le:att}, each meeting \(A\) only in the relative interior of one side. Call \(i\) \emph{exceptional} if some cavity of \(A\cup D_i\) has a cell touching a corner of \(A\) or a side other than the one \(D_i\) meets. At most four indices are exceptional.
\end{lemma}
\begin{proof}
If a cavity reaches a different side, the cells immediately outside that side are all unoccupied, so it reaches both corners of the side. Assign each exceptional index to one corner reached by such a cavity. If \(i\) and \(j\) were assigned to the same corner, the three cells just outside the corner would be unoccupied and connected by side steps. They would lie in a single face of \(A\cup D_i\cup D_j\), which by Lemma~\ref{le:split} cannot be a cavity of both \(A\cup D_i\) and \(A\cup D_j\).
\end{proof}

\subsection{The cluster forest}\label{sec:clusters}

\begin{lemma}\label{le:bags}
An exposed family with contact graph of treedepth at most \(t\) can be partitioned into \emph{clusters} of at most \(b_t=2\cdot17^t\) blocks, arranged in a rooted forest of height at most \(t\), with the following properties.
\begin{enumerate}
\item Each contact is within a cluster or between a cluster and its parent. For a nonroot cluster \(K\), all contacts with its parent lie in the relative interior of one side of a single parent block \(A\). Call \(A\) the \emph{incoming block} of \(K\) and that side its \emph{incoming side}.
\item Write \(K^+=K\cup\{A\}\) for a nonroot cluster and \(K^+=K\) for a root. The cavities of the family are precisely the cavities of the sets \(K^+\), each occurring once and keeping its frame. Cavities sharing a grid vertex occur in the same \(K^+\).
\item A cell of a cavity of \(K^+\) can meet the incoming block only in the relative interior of the incoming side.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix ranks witnessing treedepth at most \(t\). The root of any connected subfamily is its unique minimum-rank block. Start separately in each connected component. A recursive subproblem consists of a connected family \(D\) and possibly an incoming block \(A\) outside it. The only outside contacts of \(D\) are with \(A\), on the relative interior of the incoming side.

Begin \(K\) with the root of \(D\). Distinguish the blocks of \(K\) and the incoming block if present. Every component of \(D\setminus K\) touches \(K\), by connectedness. In one round add the root of each of the following components to \(K\).
\begin{enumerate}
\item Add roots of components that contain a distinguished corner or touch two distinct distinguished sides, as in Lemma~\ref{le:att}.
\item Among components meeting just one distinguished block on a single open side, add the roots of those exceptional at that block in Lemma~\ref{le:wrap}.
\end{enumerate}
There are at most \(|K|+1\) distinguished blocks before the round. The lemmas add at most \(16(|K|+1)\) roots, so \(|K|+1\) grows by a factor of at most \(17\). Distinguish the new blocks and repeat. A component left unchanged in a round remains unchanged thereafter. All new distinguished blocks lie in other components, and the test in Lemma~\ref{le:wrap} depends only on this component and its sole neighbor. For a component whose root is removed, every remaining component has strictly larger minimum rank. Thus \(t\) rounds suffice. Since \(|K|+1\) starts at two, \(|K|\le b_t\).

Each remaining component now meets just one distinguished block on a single open side, and it is not exceptional there. Its neighbor belongs to \(K\), since it touches \(K\). Recurse on the component with this neighbor as its incoming block. In particular, the component no longer touches the incoming block of \(D\). The minimum rank increases at each recursive step, proving the height bound and the contact assertion.

Apply Lemma~\ref{le:split} first to distinct connected components. At each cluster split off each child subproblem with its incoming block, keeping that block also in the parent's part. Only that block has contacts into the child from outside. The parts left after all splits are the sets \(K^+\), which need not themselves be connected. This proves the second assertion. A cavity of a nonroot \(K^+\) was already a cavity of its full subproblem together with the incoming block at the time of the split. The test in Lemma~\ref{le:wrap} at that split proves the last assertion.
\end{proof}

\section{A short list for one exposed layer}\label{sec:library}

The \emph{exposed layer} of a packing consists of its exposed blocks. The remaining blocks lie in cavities of that layer, where we can apply the same construction again. Since many placements can share a type, even a cluster of bounded size may have many realizations. We select \((g+J+2)^{O_t(1)}\) placements without knowing the comparison packing. Under the hypotheses of Lemma~\ref{le:library}, these placements suffice to preserve the ordinary weight and the protected price of the layer and its fillings.

\subsection{Records and their keys}

A \emph{record} specifies an ordered nonempty tuple \(K\) of at most \(b_t\) placements and, optionally, an incoming placement \(A\) with one specified side of its block. Write \(K^+=K\cup\{A\}\) when \(A\) is present and \(K^+=K\) otherwise. The record also specifies a subset of the cavities of \(K^+\) and, for each chosen cavity, a packing called its \emph{filling}. We apply three \emph{record tests}.
\begin{enumerate}
\item The blocks of \(K^+\) form an exposed family when drawn alone. If \(A\) is present, every contact of a block of \(K\) or a chosen cavity cell with the block of \(A\) lies in the relative interior of the specified side.
\item The placements of \(K^+\) and of all fillings are distinct and together form a packing in their actual coordinates.
\item Every cell of a filling block lies in its chosen cavity.
\end{enumerate}
The record \emph{contributes} the placements in \(K\) and in its fillings. The incoming placement belongs to the parent and is used only for testing compatibility.

The types in \(K^+\) fix the cells occupied by these blocks on the board of Section~\ref{sec:geo}, hence also their cavities. The \emph{key} consists of the ordered types in \(K\), the incoming type and side if present, the set of chosen cavities and the two integer totals of the contribution, each in \([0,GJ]\). We allow any finite collection of records passing the tests. Section~\ref{sec:fill} specifies the collection used by the algorithm.

\paragraph{Thresholds.}
For a record with incoming placement \(A\), let \(e\in\{x,-x,y,-y\}\) be the coordinate increasing outwards perpendicular to the specified side. Write \(\operatorname{first}_e(R)\) and \(\operatorname{last}_e(R)\) for the two endpoints, in increasing order, of the projection of the actual rectangle in this coordinate. For the left side \(e=-x\), so \(\operatorname{last}_{-x}(R)\) is minus the left endpoint of \(R\).

A contributed block touching the block of \(A\) shares a side segment of positive length with it. A point contact would be at a corner of \(A\), which test~1 excludes. Test~2 and property~\ref{block:side} of Section~\ref{sec:candidates} therefore give, for its placement \(R\),
\[
               \operatorname{last}_e(A)\le \operatorname{first}_e(R).
\]
We may replace \(A\) by any placement \(A'\) of its type satisfying \(\operatorname{last}_e(A')\le\operatorname{last}_e(A)\). Property~\ref{block:side} preserves compatibility at the contacts, and property~\ref{block:apart} applies to all disjoint blocks. We call \(\operatorname{last}_e(A)\) the \emph{threshold} of this record. A record without an incoming placement needs no threshold.

\subsection{Choosing representatives}

Start with an empty list of placements. In each of \(t\) rounds, let \(S\) be the list at the start of the round. For each record, each \(R\) in its ordered tuple \(K\) and each \(e\in\{x,-x,y,-y\}\), compute
\begin{equation}\label{eq:rank}
        \big|\{H\in S:\operatorname{first}_e(H)<\operatorname{last}_e(R)\}\big|.
\end{equation}
The count tells us which listed placements start before the last endpoint of \(R\) in direction \(e\). Indeed, for fixed \(S,e\) the counted sets are nested as that endpoint increases, so two equal counts give the same set. This lets us preserve each side contact with an already listed placement.

Group the records by key and by the ordered vector of these counts. In each group choose a record of largest threshold, or the first record if there is no incoming placement. The key fixes the incoming type and side, so the thresholds in a group refer to the same direction. Append all contributed placements of the chosen records, including their fillings, and suppress duplicates. Use the same \(S\) throughout a round. Since the cluster forest has height at most \(t\), there are enough rounds to choose children before parents.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.91cm,y=.53cm,font=\small]
 \filldraw[draw=ink,fill=ink!6,thick] (2,0) rectangle (4,8);
  \filldraw[draw=teal,fill=teal!5,thick] (11,3) rectangle (13,5);
 \filldraw[draw=teal,fill=teal!9,thick] (4,1) rectangle (9,2);
 \filldraw[draw=teal,fill=teal!9,thick] (4,6) rectangle (9,7);
 \filldraw[draw=teal,fill=teal!9,thick] (9,1) rectangle (11,7);
 \filldraw[draw=rust,fill=rust!8,thick] (4,2.9) rectangle (9,5.1);
  \filldraw[draw=teal,fill=teal!5,thick] (0,2.9) rectangle (2,5.1);
  \foreach \x/\y/\n/\col in {1/4/H/teal,3/4/A/ink,6.5/1.5/{K_1}/teal,6.5/6.5/{K_2}/teal,6.5/4/F/rust,10/4/{K_3}/teal,12/4/{K'_1}/teal}
     \node[\col] at (\x,\y) {\(\n\)};
  \draw[ink!75,thin,densely dashed] (4.09,2.10) rectangle (8.91,5.9);
  \node[ink,inner sep=.5pt] at (6.5,5.48) {\(U\)};
  \node[ink,inner sep=.5pt] at (6.5,2.54) {\(U\)};
 \draw[rust,line width=1.6pt] (4,1)--(4,2) (4,2.9)--(4,5.1) (4,6)--(4,7);
 \draw[teal,line width=.5pt] (4,.68)--(4,.35)--(11,.35)--(11,.68);
  \node[below,teal] at (7.5,.35) {\(K=(K_1,K_2,K_3)\)};
\end{tikzpicture}
\caption{The cluster \(K\) and its incoming block \(A\) enclose the dashed cavity \(U\), with filling \(F\). Thick segments mark contacts on the right side of \(A\). The threshold is the right endpoint of the actual rectangle before rounding. The child cluster \(K'=\{K'_1\}\) has incoming block \(K_3\). The singleton cluster \(\{H\}\) is a sibling of \(K\) with incoming block \(A\). Equal counts in~\eqref{eq:rank} keep \(K_3\) to the left of \(K'_1\), and later keep \(A\) between \(H\) and the contributions of \(K\).}
\label{fig:records}
\end{figure}

\begin{lemma}\label{le:library}
Consider an exposed layer whose contact graph has treedepth at most \(t\), partitioned into clusters as in Lemma~\ref{le:bags}. Suppose it forms a packing together with fillings in some of its cavities. If the collection contains each cluster with its actual incoming placement and side, if any, and its assigned fillings, then the final list contains a packing of the same ordinary weight and protected price. For fixed \(t\) the list has size \((g+J+2)^{O_t(1)}\), independently of the size of the collection.
\end{lemma}
\begin{proof}
Call the clusters, placements and fillings of the given packing \emph{original}. Assign each cluster the height of its subtree, with leaves at height one. Replace the record of a cluster of height \(r\) by its representative from round \(r\). Its key fixes the cells occupied by \(K^+\), the chosen cavities and the two contributed totals.

A contact between contributions from different clusters must involve an incoming block. For the exposed blocks this is Lemma~\ref{le:bags}(1). A filling block can touch only those exposed blocks in the frame of its cavity. By Lemma~\ref{le:bags}(2), the frame lies in \(K^+\), so the incoming block is its only possible member outside \(K\). By the same assertion, cavities of different clusters share no grid vertex, so their fillings cannot touch. These restrictions depend only on the cluster blocks and chosen cavities and therefore hold after replacement.

Fix a child cluster and let \(A\) be its original incoming placement in the parent cluster. The child's representative has threshold at least \(\operatorname{last}_e(A)\), so each of its contributions \(H\) touching that block satisfies
\[
            \operatorname{last}_e(A)\le\operatorname{first}_e(H).
\]
The child has smaller subtree height, so \(H\) is already on the list used for the parent. Let \(A'\) be the placement replacing \(A\) in the parent's representative. Its count in direction \(e\) agrees with that of \(A\) in~\eqref{eq:rank}. By nesting, \(H\) remains outside the counted set, giving \(\operatorname{last}_e(A')\le\operatorname{first}_e(H)\). The strict comparison in~\eqref{eq:rank} allows equality here. By property~\ref{block:side} of Section~\ref{sec:candidates}, \(H\) and \(A'\) are compatible.

This proves compatibility across all clusters, including their fillings (Figure~\ref{fig:records}). Each record is itself a packing. No placement can occur twice among the contributions, since its open rectangle would meet itself. The contributions therefore have the original totals.

There are \(O((g+1)^4)\) types. Each key uses at most \(b_t+1\) types, an optional side, a subset of the cavities and a pair of totals in \([0,GJ]^2\). The sides of \(b_t+1\) rectangles divide the board into \(O(b_t^2)\) rectangular regions, so there are at most that many cavities. Thus the number of keys is \(\kappa=(g+J+2)^{O_t(1)}\).

Let \(s_r\) be the number of placements before round \(r\). Each key uses at most \(4b_t\) counts in \([0,s_r]\) to form groups, and a chosen record adds at most \(G\) placements. Hence
\[
       s_1=0,\qquad s_{r+1}\le s_r+G\kappa(s_r+1)^{4b_t}.
\]
For fixed \(t\), iterating gives \(s_{t+1}=(g+J+2)^{O_t(1)}\).
\end{proof}

\section{Combining the layers}\label{sec:runs}

We finish the proof of Theorem~\ref{th:local}. Set \(\sigma=\alpha/2\). By Lemma~\ref{le:delete}, every comparison packing with totals \((a,p)\) has a subpacking of contact treedepth at most \(t=t(\sigma)\) with totals at least \(((1-\sigma)a,p)\). It remains to keep at least \(1-\sigma\) of the ordinary weight of such a subpacking and its full protected price.

We use a dynamic program over cavities, in order of increasing size. For each cavity we combine its exposed layer with packings already computed for smaller cavities. Lemma~\ref{le:library} gives a short list of placements for this step, and Lemma~\ref{le:small} finds packings on the list. We set aside one large child, when there is one, to avoid charging it a loss at every enclosing layer.

\subsection{States and eligible packings}\label{sec:states}

A state specifies an \emph{outside tuple} \(B\) of at most \(b_t+1\) compatible placements whose blocks form an exposed family, a cavity \(E\) of \(B\) called the \emph{region}, and the following permissions. A cell of \(E\) is \emph{specified} if it is diagonally adjacent to a cell in a different face of \(B\). This can happen only at a pinch, which uses a corner of a block of \(B\) (Section~\ref{sec:geo}). There are at most \(4|B|\) specified cells. At each one a \emph{permission} either forbids occupation or names the only placement allowed to occupy it. The cell may always be left empty.

Blocks in different cavities can touch only at a pinch. The permissions let us choose the packings on the two sides independently, as in Figure~\ref{fig:states}. Each tuple \(K^+\) of Lemma~\ref{le:bags}, together with one of its cavities and any choice of permissions, defines a state. We also use an \emph{outer state} with empty outside tuple, no specified cells and region equal to the board without its border.

A placement is \emph{eligible} in a state if all its block cells lie in \(E\), its actual rectangle is disjoint from those of \(B\), and the permission at every specified cell it occupies names that placement. A packing is eligible if all its members are eligible.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.61cm,y=.54cm,font=\small,
    outside/.style={fill=black!18,draw=black!66,line width=.6pt},
    active/.style={fill=teal!17,draw=teal,line width=.72pt},
    inner/.style={fill=rust!9,draw=rust,line width=.8pt}]
  \fill[ink!3] (1,1) rectangle (12,10);
  \fill[white] (2,2) rectangle (6,5) (6,5) rectangle (10,8);
  \foreach \a/\b/\c/\d in {0/0/2/2,0/2/1/10,0/10/12/11,12/0/13/10,2/0/12/1}
    \path[outside] (\a,\b) rectangle (\c,\d);
  \foreach \a/\b/\c/\d in {1/5/6/6,1/2/2/5,2/1/6/2,6/1/7/4,6/4/10/5,5/6/6/8,5/8/11/9,10/4/11/8}
    \path[active] (\a,\b) rectangle (\c,\d);
  \path[inner] (4,3) rectangle (6,5);
  \path[inner] (6,5) rectangle (8,7);
  \node at (1,1) {\(B\)};
  \node[ink] at (2.8,8.2) {\(E\)};
  \node[teal] at (7.8,8.48) {\(\OO\)};
  \node[ink] at (3,3.6) {\(U_1\)};
  \node[ink] at (9,6.5) {\(U_2\)};
  \node[rust] at (5,4) {\(H_1\)};
  \node[rust] at (7,6) {\(H_2\)};
  \fill[ink] (11.75,9.75) rectangle (12,10);
  \foreach \a/\b in {6/5,2/2}{
    \draw[ink,thick] (\a-.25,\b-.25) rectangle (\a+.25,\b+.25);
    \draw[ink,thin] (\a-.25,\b)--(\a+.25,\b) (\a,\b-.25)--(\a,\b+.25);
  }
  \draw[rust,very thick] (2,2)--(2.25,2.25) (2,2.25)--(2.25,2);
  \begin{scope}[shift={(14.3,6.15)},x=.96cm,y=.96cm]
    \path[active] (0,1) rectangle (1,2) (1,0) rectangle (2,1);
    \path[inner] (0,0) rectangle (1,1) (1,1) rectangle (2,2);
    \node[rust] at (.5,.5) {\(H_1\)};
    \node[rust] at (1.5,1.5) {\(H_2\)};
    \fill[ink] (1,1) circle (1.5pt);
    \node[anchor=west,align=left,inner sep=0pt,text=ink] at (2.35,1.49) {Two child regions};
    \node[anchor=west,align=left,inner sep=0pt,font=\footnotesize] at (2.35,.70)
       {Only the indicated\\occupants are allowed.};
  \end{scope}
  \begin{scope}[shift={(14.3,1.05)},x=.96cm,y=.96cm]
    \path[active] (0,1) rectangle (1,2) (1,0) rectangle (2,1);
    \path[outside] (0,0) rectangle (1,1);
    \path[draw=ink] (1,1) rectangle (2,2);
    \draw[rust,line width=1.1pt] (1.26,1.26)--(1.74,1.74) (1.26,1.74)--(1.74,1.26);
    \node at (.5,.5) {\(B\)};
    \fill[ink] (1,1) circle (1.5pt);
    \node[anchor=west,align=left,inner sep=0pt,text=ink] at (2.35,1.49) {Boundary of \(E\)};
    \node[anchor=west,align=left,inner sep=0pt,font=\footnotesize] at (2.35,.70)
       {The marked cell of \(U_1\)\\must stay empty.};
  \end{scope}
\end{tikzpicture}
\caption{The gray outside tuple \(B\) encloses \(E\). The dark square at the upper right is a specified cell of \(E\). Removing \(B\) leaves the teal exposed layer \(\OO\) with two cavities. The insets enlarge four cells at each pinch. At the common corner of \(U_1,U_2\) the permissions keep the original placements \(H_1,H_2\) compatible. At the lower left of \(U_1\), an occupant next to the complement of \(E\) would itself have been exposed.}
\label{fig:states}
\end{figure}

\begin{lemma}[Replacing the contents of cavities]\label{le:recurse}
Let \(\mathcal Z\) be an eligible packing of contact treedepth at most \(t\) in a state with region \(E\). Determine its exposed layer \(\OO\) by drawing \(\mathcal Z\) alone, without the outside tuple. Then the following hold.
\begin{enumerate}
\item Every member of \(\mathcal Z\setminus\OO\) lies in a cavity of \(\OO\), and each cavity \(U\) of \(\OO\) satisfies \(U\subsetneq E\).
\item For each \(U\) we can choose a state with region \(U\), called its \emph{child state}, in which all the original placements inside \(U\) are eligible.
\item For these choices, any eligible packing in each child state combines with \(\OO\) to give an eligible packing in the parent state.
\end{enumerate}
\end{lemma}
\begin{proof}
If \(\mathcal Z\) is empty there are no cavities and the conclusions hold. Otherwise, first observe that the cells outside \(E\) are connected by side steps. For the outer state they form the border. In every other state each block of \(B\) neighbors the exterior of \(B\). At a diagonal contact, each intervening cell either belongs to a block of \(B\) or shares a side with the exterior and so is itself exterior. Thus one can reach the exterior from each block by side steps outside \(E\). Every other cavity of \(B\) shares a side with a block of \(B\).

Consequently all cells outside \(E\) are in the exterior of \(\mathcal Z\). A path of side steps from the border to a nonexposed block first meets a block of \(\OO\). Hence each nonexposed block lies in a cavity of \(\OO\). These cavities lie strictly inside \(E\), since the blocks of \(\OO\) themselves occupy cells of \(E\).

For each cavity \(U\), let \(K^+\) be the unique tuple of Lemma~\ref{le:bags} having \(U\) as a cavity. Use \(K^+\) as the child's outside tuple. Removing the other exposed blocks leaves \(U\) and its frame unchanged. A cell of \(U\) diagonally adjacent to a different face of \(\OO\) still has an unoccupied diagonal neighbor outside \(U\), so it is specified in the child. At each specified cell allow only its occupant in \(\mathcal Z\), and forbid occupation if the cell was empty. This makes all original placements in \(U\) eligible.

Now choose an eligible packing in each child. Its blocks can touch \(\OO\) only on the frame of \(U\), which belongs to the child's outside tuple. Eligibility ensures compatibility there. Blocks in different cavities can touch only across a pinch, at two specified cells. If either cell was empty in \(\mathcal Z\), the permission forbids contact. Otherwise only the two original occupants can meet, and they are compatible.

Finally, a cell of \(U\) neighboring the complement of \(E\) is at a pinch with the exterior of \(\OO\). The child forbids occupation there, since an original block occupying the cell would itself have been exposed. The new blocks therefore touch no block of \(B\) and occupy no specified cell of the parent. Together with \(\OO\) they give an eligible packing in the parent.
\end{proof}

\subsection{Filling the states}\label{sec:fill}

Enumerate all states, including every choice of permissions, and process them in order of increasing region size. For region \(E\), try \(X=\varnothing\) and every packing \(X\) stored at a state with region \(U\subsetneq E\). For each \(X\) eligible in the present state, proceed as follows.
\begin{enumerate}
\item \emph{Form the records.} Enumerate the tuples \(K\), optional incoming placements and sides of Section~\ref{sec:library}. For each tuple, enumerate all subsets of the cavities of \(K^+\) strictly contained in \(E\). For each subset try all combinations of one stored filling per chosen cavity, ranging over all permissions for that tuple and cavity. Keep the records passing the three tests of Section~\ref{sec:library} for which every contributed placement is eligible in the present state and disjoint from \(X\).
\item \emph{Select representatives.} Apply Lemma~\ref{le:library} to this collection. Each placement on the resulting list is eligible and disjoint from \(X\), since both conditions were tested before selection.
\item \emph{Combine the packings.} Apply Lemma~\ref{le:small} to the list with
\[
                       \theta=\frac{\sigma}{1+\ceil{\log_2 G}} .
\]
Adjoin \(X\) to each returned packing. The preceding tests ensure that the union is a feasible, eligible packing.
\end{enumerate}
Across all choices of \(X\), store one packing for each pair of integer totals attained, always including the empty packing. Return the packings stored at the outer state, where every packing is eligible.

\begin{proof}[Proof of Theorem~\ref{th:local}]
We induct on the number of cells in the region of a state. For every integer \(i\ge0\), each eligible packing of contact treedepth at most \(t\), size at most \(2^i\) and totals \((a',p')\) has a stored answer with totals at least
\begin{equation}\label{eq:budget}
                         \big((1-\theta)^{i+1}a',\,p'\big).
\end{equation}
The empty packing is stored. For a nonempty packing, choose the child states of Lemma~\ref{le:recurse}. Each has fewer cells, so the induction hypothesis applies for every \(i\). When \(i=0\), the sole member is exposed. For \(i\ge1\), at most one child contains more than \(2^{i-1}\) members of the original packing. If such a child exists, designate it and take its stored answer with parameter \(i\) as \(X\). Otherwise take \(X=\varnothing\). Use the answers with parameter \(i-1\) for all other nonempty children.

By Lemma~\ref{le:recurse} these answers combine with the original exposed layer. Its clusters with their chosen fillings, omitting the designated cavity, occur in the collection for this \(X\). Lemma~\ref{le:library} gives a packing on the list with exactly their two totals. Even if the contacts change, Lemma~\ref{le:small} applies because it imposes no condition on contacts.

Let \(a_{\OO}\), \(a_X\) and \(a_j\) be the \emph{original} ordinary weights of the exposed layer, the designated child and the other children, respectively. With \(a_X=0\) if no child was designated, we have \(a'=a_{\OO}+a_X+\sum_j a_j\). By induction \(X\) has weight at least \((1-\theta)^{i+1}a_X\), and the answer for child \(j\) has weight at least \((1-\theta)^i a_j\). Lemma~\ref{le:small} retains the full price and at least \(1-\theta\) of the combined ordinary weight of the layer and these other answers. We add \(X\) unchanged. Thus the stored answer has price at least \(p'\) and ordinary weight at least
\[
 (1-\theta)\Big(a_{\OO}+(1-\theta)^i\sum_j a_j\Big)+(1-\theta)^{i+1}a_X
       \ \ge\ (1-\theta)^{i+1}a',
\]
which proves~\eqref{eq:budget}.

In the outer state take \(i=\ceil{\log_2 G}\), since a packing has at most \(G\) members. By Bernoulli's inequality, \((1-\theta)^{i+1}\ge1-(i+1)\theta=1-\sigma\). Including the initial deletion, we retain at least \((1-\sigma)^2a\ge(1-\alpha)a\) and the full protected price \(p\).

For the time bound, a tuple has at most \(b_t+1\) placements. We can find its cavities and specified cells from the grid of its block sides. There are \(O_t(1)\) cavities and at most \(4|B|\) permissions, so the number of states is \((n_Q+2)^{O_t(1)}\). Each stores at most \((GJ+1)^2\) packings. This gives \((n_Q+g+J+2)^{O_t(1)}\) choices of \(X\) per state. For fixed \(t\) we can enumerate and test the records in polynomial time.

Put \(P=g+J+2\). Permissions affect which records we consider but do not enter their keys. Thus Lemma~\ref{le:library} bounds the length \(u\) of each list by \(P^{O_t(1)}\), independently of \(n_Q\). Since \(\log^4(u+2)/\theta=O_\alpha(\log^5 P)\), each call to Lemma~\ref{le:small} takes time \(2^{O_{d,\alpha}(\log^5 P)}\) times a polynomial in the input length and \(P\). Multiplying by the number of states and choices of \(X\) gives the claimed bound.
\end{proof}

\paperpart{III}{The ordinary guillotine dynamic program}
\section{Guillotine colorings}\label{sec:color}

\paragraph{The ordinary recurrence.}
Abed et al.~\cite[Section~4]{abed} gave a dynamic program for finding a largest guillotine-separable subfamily. For the weighted version, assume that side coordinates on each axis are distinct, as discussed in Section~\ref{sec:rank}. The lines through input sides form a grid. For each grid box \(Q\), let \(V(Q)\) be the maximum weight of a guillotine-separable packing in \(Q\). Then
\[
 V(Q)=\max\left\{\max_{R\subseteq Q}w_R,\quad
                  \max_{Q_1,Q_2}\bigl(V(Q_1)+V(Q_2)\bigr)\right\},
\]
where the second maximum ranges over the guillotine cuts of \(Q\) along internal grid lines and an empty maximum is zero. A cut between two nonempty groups can be moved to the extreme side of the first group. We restrict later cuts to the smaller piece and extend them across the empty strip added to the larger one. Thus \(O(n^4)\) grid boxes and \(O(n)\) cuts per box suffice.

\paragraph{Cuts at tied sides.}
Two nonempty groups admit a vertical cut between them exactly when the rightmost end in the left group is at most the leftmost start in the right group. The analogous test applies horizontally. Ranking ends before starts preserves both tests. We can therefore turn the lower-bound examples for Theorem~\ref{thm:color} into disjoint closed rectangles without changing their guillotine colorings.

For closed inputs, ranking starts before ends preserves precisely the splits with a strict gap. The ranked program computes the optimum under this stricter rule, which can be smaller than \(\gopt\). Applying Theorem~\ref{thm:color} to the ranked image of an optimal packing proves the same upper bound even for this smaller value.

Let \(s\) be the number of rectangles to be colored. In the proof of the upper bound they have positive area and pairwise disjoint interiors. We may cut along a side of a rectangle we keep or through a rectangle we discard.

\paragraph{Cuts and pieces.}
A \emph{cutting tree} for a box \(Q\) is a binary tree of boxes rooted at \(Q\). Each internal node represents a guillotine cut dividing its box into two \emph{pieces}, its children. A \emph{fragment} of a rectangle or box in a piece is its intersection with that piece when the intersection has positive area. A cut is \emph{clean} with respect to a family if it enters none of its members' interiors. To \emph{trim} an object we cut along its sides, omitting cuts that already lie on a wall.

\paragraph{Idea of the proof.}
We split the packing into at most four families. In each family a node of a forest holds a row of rectangles crossing a common line and boxes above and below the line. A vertical cut between two row members can pass through many boxes lower in the forest. To keep track of the damage, we mark its horizontal coordinate in the boxes it enters.

We record some coordinates individually as black marks and defer the row members they meet to a later round. A long sequence of cuts from one node can instead be treated as a group of red marks. At each later node we arrange that at most one such group is present, so avoiding the color that made these cuts suffices for the whole group.

If each row has at most \(k\) members, a round uses a constant number of colors and defers at most \(O(\log^2(k+2))\) members per row, independently of the depth of the forest. The deferred members stay in their original rows for the next round.

\subsection{A forest of rows}\label{sec:colortree}

\paragraph{Row forests.}
In a \emph{row forest}, each node \(v\) has a box \(Q_v\), a row \(\A_v\) of rectangles and a horizontal \emph{row line} \(L_v\), as in Figure~\ref{fig:rowforest}(a).
\begin{enumerate}[label=(\roman*),topsep=3pt,itemsep=1pt]
\item The row members and child boxes lie in \(Q_v\) and have pairwise disjoint interiors.
\item Every row member crosses \(L_v\) in its interior. Its open horizontal projection is therefore disjoint from those of the other row members.
\item Each child box lies above or below \(L_v\).
\item Ignoring the row, we can separate the child boxes by guillotine cuts in \(Q_v\). The root boxes are also guillotine separable.
\item Every rectangle in the family appears in exactly one row. Rows may be empty.
\end{enumerate}
We exchange the axes for a family when necessary to make its rows horizontal.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.95cm,y=.86cm,font=\small,
    row/.style={draw=ink,line width=.66pt,fill=ink!8},
    child/.style={draw=teal,line width=.7pt,fill=teal!8},
    slice/.style={rust,densely dashed,line width=.95pt}]
\begin{scope}
  \draw[ink] (0,0) rectangle (7.35,4.2);
  \path[child] (.34,2.94) rectangle (2.86,3.85);
  \path[child] (3.22,3.16) rectangle (6.48,3.85);
  \path[child] (1.32,.29) rectangle (6.82,.99);
  \foreach \a/\b/\c/\d in {.51/1.33/1.77/2.56,2.32/1.54/4.16/2.66,4.89/1.28/6.44/2.87}
    \path[row] (\a,\b) rectangle (\c,\d);
  \draw[ink,densely dashed] (0,2.09)--(7.35,2.09);
  \node[ink] at (6.93,2.41) {\(L_v\)};
  \node[ink] at (6.96,3.68) {\(Q_v\)};
  \node[teal] at (1.60,3.38) {\(Q_{u_1}\)};
  \node[teal] at (4.85,3.50) {\(Q_{u_2}\)};
  \node[teal] at (4.07,.64) {\(Q_{u_3}\)};
  \node[below=3pt] at (3.675,0) {(a) One row and three child boxes};
\end{scope}
\begin{scope}[xshift=8.52cm]
  \draw[ink] (0,0) rectangle (7.35,4.2);
  \path[row] (2.32,3.09) rectangle (4.86,3.86);
  \path[row] (3.38,.35) rectangle (5.94,1.01);
  \path[row] (5.36,1.65) rectangle (6.73,2.77);
  \path[child] (0,1.40) rectangle (3.96,2.65);
  \path[child] (0,.22) rectangle (1.83,.85);
  \draw[teal,line width=1.4pt] (0,1.4)--(0,2.65) (0,.22)--(0,.85);
  \node[teal] at (1.82,2.03) {\(A\)};
  \draw[slice] (3.96,0)--(3.96,4.2);
  \draw[slice] (0,1.4)--(3.96,1.4) (0,2.65)--(3.96,2.65);
  \node[rust,anchor=west,inner sep=1pt] at (4.12,2.1) {\(x\)};
  \node[below=3pt] at (3.675,0) {(b) Isolating a left-wall fragment};
\end{scope}
\end{tikzpicture}
\caption{In (a) the three gray rectangles cross \(L_v\). Ignoring them, one can separate the child boxes by a horizontal cut and then a vertical cut. In (b) the preliminary tree cuts at the right edge \(x\) of \(A\), assigning the two gray rectangles it crosses. The two horizontal cuts isolate \(A\) in the left piece and leave empty walls in the pieces above and below.}
\label{fig:rowforest}
\end{figure}

\begin{lemma}\label{lem:tree}
Every packing can be partitioned into at most four families, each admitting a row forest after a possible exchange of axes.
\end{lemma}
\begin{proof}
In a preliminary cutting tree we deliberately cut through rectangles. Assign each rectangle to the node of the first cut through its interior. Stop on a branch when its piece contains no unassigned rectangle.

In each piece we record every previously assigned rectangle with a positive-area fragment at one wall. The fragment touches that wall, which lies on the line of its first cut. We maintain two conditions.
\begin{enumerate}[label=(R\arabic*),topsep=3pt,itemsep=1pt]
\item All records at any one wall come from a single earlier node.
\item At the start of each recursive call at least one wall has no records.
\end{enumerate}
Initially all four walls are empty. Rotate the picture so that the right wall is empty.

\emph{Both vertical walls are empty.}
Cut vertically through any unassigned rectangle. In each child record the newly assigned rectangles on the new wall. Retain the other records wherever the corresponding fragments still have positive area. Each child has an empty outer wall.

\emph{The left wall has records.}
Choose a fragment \(A\) recorded on the left wall and extending farthest to the right. Cut vertically at its right edge, omitting the cut if \(A\) already spans the width of the piece. If there is a right piece, all old left records disappear there. Its left wall receives the new records and its right wall stays empty.

In the left piece the right wall receives the new records, so temporarily all walls may have records. Before recursing, isolate \(A\), which now spans the width, by cutting along its top and bottom edges (Figure~\ref{fig:rowforest}(b)). The cuts enter no other rectangle interior. In each remaining piece the new horizontal wall is empty, since no other fragment can extend through \(A\). Keep the other records wherever their fragments still have positive area.

This preserves (R1) even when a vertical cut divides a fragment recorded on the top or bottom wall, since both parts keep their original wall. It also restores (R2). On every continuing branch either a new rectangle is assigned or the number of previously assigned originals meeting the open piece decreases because \(A\) disappears. Thus every rectangle eventually has a first cut.

For each orientation separately, label the nodes assigning rectangles with parities \(0\) and \(1\), working from the root down. At a vertical cut at least one vertical wall is empty, and the other has records from at most one earlier vertical cut. Choose the opposite parity if such a record exists and either parity otherwise. Use the same rule for horizontal cuts. The clean cuts isolating \(A\) assign nothing.

For each parity of horizontal cuts, take the corresponding pieces as boxes, making the nearest strict ancestor of that parity and orientation the parent. The rectangles assigned at each node form its row. By the parity rule each row misses the interiors of its child boxes, and its cut places each child above or below the row line. Replaying the preliminary tree until these children are reached separates their boxes when the row is ignored. The same argument separates the roots. Exchange the axes for the two parities of vertical cuts.
\end{proof}

\paragraph{Local plans and their composition.}
A \emph{plan} at \(v\) is a cutting tree in \(Q_v\). It isolates specified members of \(\A_v\) intact and each positive-area fragment of each child box in its own piece. We trim to the sides of the isolated objects. A plan \emph{protects} a child or fragment if none of its cuts enters that object's interior. The \emph{default plan} ignores the row and separates the child boxes intact. In a region containing no row member we wish to keep, we finish by restricting this plan to the region.

To restrict a cutting tree to a rectangle, intersect its pieces with the
rectangle, drop zero-area intersections and suppress empty cuts. This
introduces no new cut segments. After a plan has isolated a child in
several fragments, we may apply the child's plan separately in all of
them by restriction. A row member chosen by its own plan is therefore
saved if no earlier plan on its path cuts its interior. In counting
possible damage to a child, we count only coordinates of cut segments
entering its interior. Default completions cost nothing in this count.

\subsection{Three ways to separate a row}\label{sec:colorplans}

Work in one box or in a vertical strip of it after preliminary vertical cuts. In a strip we use the child fragments as children and consider only row members lying wholly in the strip. Through the end of Section~\ref{sec:colorround}, each row has at most \(k\ge1\) members, and we set
\begin{equation}\label{eq:rowparameters}
 h=h(k)=\ceil{\log_2(2k+1)},\qquad b=b(k)=20(h+1).
\end{equation}

\paragraph{Balanced vertical cuts.}
The \emph{balanced search} keeps the entire row and sends only vertical cuts through child interiors. List the distinct abscissas of vertical sides of row members strictly inside the strip, at most \(2k\) coordinates. Cut at their median and recurse on each side. After at most \(h\) levels every listed coordinate has been used.

Before splitting a strip and again in the final strips, remove every child fragment that spans its width by cutting along the fragment's top and bottom. These cuts are clean since the fragment occupies the whole width throughout its open height interval. Continue the search in the remaining pieces. A final strip containing a row member has the width of that member, so the horizontal trims isolating it are also clean.

At any depth a child can receive a vertical cut only in a strip containing one of its two horizontal endpoints strictly inside. Elsewhere the child either has no interior or spans the full width. Thus a child receives at most \(2h\) vertical cut coordinates and no horizontal ones, even if we first divide the box into arbitrarily many vertical strips and run a separate search in each.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.98cm,y=.91cm,font=\small,
  protected box/.style={draw=teal,fill=teal!10,line width=.7pt},
  member/.style={draw=ink,fill=ink!8,line width=.7pt},
  cut/.style={draw=rust,densely dashed,line width=.85pt}]
\draw[black!50] (0,0) rectangle (6.7,3.8);
\draw[teal,line width=1.1pt] (0,0)--(0,3.8);
\path[protected box] (0,2.75) rectangle (4.75,3.46);
\path[protected box] (0,.15) rectangle (3.42,.51);
\path[member] (.43,.91) rectangle (1.53,2.31);
\path[member] (2.06,.68) rectangle (3.24,1.89);
\path[member] (4,.85) rectangle (5.81,2.03);
\path[draw=black!65,fill=black!4] (5.06,2.36) rectangle (6.38,3.41);
\draw[ink!65,densely dotted] (0,1.42)--(6.7,1.42);
\node[ink,fill=ink!8,inner sep=1pt] at (4.91,1.42) {\(A\)};
\node[teal] at (2.35,3.11) {\(P\)};
\node at (5.73,3.08) {\(D\)};
\draw[cut] (0,2.75)--(6.7,2.75);
\draw[cut] (4,0)--(4,2.75);
\node[below,inner sep=2pt] at (4,0) {\(\ell\)};
\node[below,inner sep=2pt] at (6.7,0) {\(r\)};
\node[below] at (3.35,-.45) {(a) Protecting the left wall};
\begin{scope}[xshift=7.45cm]
\draw[black!50] (0,0) rectangle (6.7,3.8);
\path[protected box] (.18,2.29) rectangle (1.96,3.50);
\path[protected box] (2.27,2.12) rectangle (4.38,3.29);
\path[protected box] (4.69,2.43) rectangle (6.40,3.55);
\draw[teal,line width=.85pt] (0,2.91)--(6.7,2.91);
\draw[ink!65,densely dotted] (0,1)--(6.7,1);
\foreach \a/\b/\c/\d/\e in {.31/1.14/.32/1.56/1,1.44/2.76/.56/1.83/2,3.01/3.64/.24/1.67/1,3.89/5.29/.53/1.73/3,5.54/6.43/.42/1.50/1}{
 \path[member] (\a,\c) rectangle (\b,\d);
 \node[ink] at ({(\a+\b)/2},1) {\(\e\)};
}
\node[below] at (3.35,-.45) {(b) Protecting a horizontal line};
\end{scope}
\end{tikzpicture}
\caption{Plans for a row (Lemmas~\ref{lem:wall} and~\ref{lem:line}). Green boxes are protected. In (a) the cut along the bottom of \(P\) precedes the cut at \(\ell\). It enters \(D\), whose left side lies between \(\ell\) and \(r\). In (b) the numbers indicate the parts of the row. The two members meeting several protected children in horizontal projection receive different numbers.}
\label{fig:protect}
\end{figure}

\begin{lemma}[Protecting a wall]\label{lem:wall}
Fix a vertical wall of a strip. There is a plan that keeps every row member in the strip and protects every child fragment touching that wall. At most \(2k\) vertical and two horizontal cut coordinates enter any child fragment.
\end{lemma}
\begin{proof}
Take the left wall to be \(x=0\). The fragments touching it, called
protected, have disjoint open height intervals. Work from right to left.
Let \(A\) be the rightmost remaining row member, with left side \(\ell\),
and let \(r\) be the current right wall, as in Figure~\ref{fig:protect}(a).

Every remaining protected fragment ending to the right of \(\ell\)
overlaps all remaining row members horizontally. Those above the row
must be wholly above every remaining member. Remove them together by
a horizontal cut at the lowest of their bottom edges. Do the same below
the row. These cuts miss the other protected interiors since their
heights are disjoint. We can now cut at \(\ell\), trim at the right side
of \(A\), and isolate \(A\) by clean horizontal cuts. Continue in the prefix
ending at \(\ell\). This uses at most two vertical cuts per member.

If a horizontal batch cut enters another child fragment \(D\), the height
of \(D\) overlaps that of the protected fragment defining the cut. That
protected fragment starts at zero and ends past \(\ell\). Consequently
the left side of \(D\) is strictly between \(\ell\) and \(r\). The prefix remaining after this step ends at \(\ell\), so the open intervals \((\ell,r)\) are disjoint over the steps. Thus only one step can send a horizontal cut through \(D\), proving the claim.
\end{proof}

\begin{lemma}[Protecting a horizontal line]\label{lem:line}
Fix a horizontal line \(L\). The row can be partitioned into at most three parts, each with a plan that keeps the part and protects every child whose interior meets \(L\). For any one child the three plans together send at most \(b\) vertical and six horizontal cut coordinates through its interior.
\end{lemma}
\begin{proof}
The protected children have disjoint open horizontal projections and
are on the same side of the row line. Suppose they are above. Form the
bipartite graph of open horizontal overlaps between row members and
protected children. Put the row members of degree at most one in the
first part. Put the others alternately in the second and third parts
in left-to-right order, as in Figure~\ref{fig:protect}(b). A protected interval meets at most two row members of degree at least two. Each such member must extend past one of its ends to meet another protected interval, and the open row intervals are disjoint. If there
are two, they are consecutive among those of degree at least two. Thus
for each part, the graph induced with all protected children consists
of stars and isolated vertices.

Call a component \emph{mixed} if it contains both a row member and a protected child. The \emph{span} of a component is the union of its open horizontal projections. This union is an interval by connectedness, and distinct spans have disjoint interiors. In a mixed component every row member lies below every protected child, since the center of the star overlaps all its leaves horizontally.

First run the balanced search on the ends of the spans of components containing row members, of which there are at most \(k\). As before, remove full-width fragments before each split and in the final strips. Within each mixed span, one horizontal cut, the \emph{separator}, puts the row members below the protected children if they still share a piece. Run a second balanced search on the row members' sides below the separator. Elsewhere finish with the default plan. None of these cuts enters a protected interior.

For each child the first search contributes at most \(2h\) vertical coordinates. A separator can enter it only in a final strip containing one of its horizontal endpoints, hence at most twice. Since all row members cross one line, after removing full-width fragments at most one piece of each strip still contains row members. Only this piece needs the second search, so each original child endpoint counts at most once per depth. This adds at most \(2h\) vertical coordinates. Summing over three plans gives \(3(2h+2h)=12h\le b\) vertical coordinates and at most six horizontal ones.
\end{proof}

\subsection{One round of coloring}\label{sec:colorround}

\begin{lemma}\label{lem:round}
Let a row forest have at most \(k\ge1\) members per row, and let \(h,b\) be as in~\eqref{eq:rowparameters}. With \(20\) colors we can color all but at most \(4b(h+1)+1\) members of each row so that each color class is guillotine separable.
\end{lemma}

\noindent\emph{Proof of Lemma~\ref{lem:round}.}
Working from the roots down, prepare up to three plans at each node. Assign each member colored in this round to a plan that keeps it. The plans at a node will receive distinct colors. To determine which earlier cuts might enter a row member, we count cuts from all the plans except the default plan, which never cuts a child.

\subsubsection{The information passed to a child}\label{sec:info}

\paragraph{Vertical cuts.}
We keep two disjoint sets of abscissas at each node, the \emph{black marks} and the \emph{red marks}. Both sets start empty at every root. On passing to a child, restrict them to its open horizontal projection. Add the abscissas of the vertical cuts entering that child as black or red marks according to the rules below. If a coordinate receives both marks, treat it as black. A black mark therefore stays black for as long as it remains in the open projection.

We set aside any row member whose open horizontal projection contains a black mark. Each mark sets aside at most one member. Call members set aside in this round \emph{exceptional}. We will color them in later rounds.

\paragraph{Horizontal cuts.}
Each node has a list of heights, with each entry labeled by the plan that produced it. Each root starts with an empty list. On passing to a child, keep just the entries strictly inside its height interval. For each plan at the parent append the distinct heights of its horizontal cuts entering this child. If several plans use a height, keep one copy per plan. Write \(m(v)\) for the length of the list at \(v\).

We will maintain three bounds at every node \(v\).
\begin{enumerate}[label=(I\arabic*),ref=I\arabic*,itemsep=2pt]
\item\label{inv:heights} The height list has length \(m(v)\le16\).
\item\label{inv:red} If there are red marks, all come from a single plan of one strict ancestor. There are at most \(2k\) red marks.
\item\label{inv:black} There are at most \(2b(h+1)\) black marks.
\end{enumerate}
The choice of plans gives (\ref{inv:heights}) and (\ref{inv:red}) in Section~\ref{sec:choose}. Inequality~\eqref{eq:block} in Section~\ref{sec:colormarks} gives (\ref{inv:black}).

\subsubsection{Choosing the plans}\label{sec:choose}

Call \(v\) an \emph{ordinary node} if \(m(v)\le14\) and a \emph{line node} otherwise. At a line node we protect all children crossed by a horizontal line at the median height.

\paragraph{An ordinary node.}
Cut at all black marks. These coordinates are already black marks in each child they enter. They divide the box into strips \(S_1,\ldots,S_{a+1}\) from left to right, where \(a\) is the number of black marks. The following rules together give one plan.
\begin{enumerate}
\item If \(i\le b\) and \(S_1,\ldots,S_i\) contain no red mark, apply Lemma~\ref{lem:wall} in \(S_i\) protecting its right wall.
\item Symmetrically, if \(S_i\) is among the last \(b\) strips and neither it nor any strip to its right contains a red mark, protect its left wall. Give rule~1 priority in a tie.
\item In every other strip use the balanced search. If the strip contains red marks, first remove full-width child fragments, then cut at the lower median red mark. This \emph{median cut} makes any row member it enters exceptional. On each side remove full-width fragments again before the balanced search.
\end{enumerate}
Call rules~1 and~2 the \emph{wall rules} and rule~3 the \emph{balanced rule}. Complete a piece with the default plan if no row member remains. A median cut leaves at most half the red marks strictly on either side and makes at most one additional member exceptional.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.93cm,y=.72cm,font=\small]
\fill[teal!9] (0,0) rectangle (2.8,2.1);
\fill[teal!9] (10.6,0) rectangle (12.5,2.1);
\draw[black!65] (0,0) rectangle (12.5,2.1);
\foreach \x in {1.4,2.8,5.1,8.5,10.6}{
 \draw[black!88,line width=.75pt] (\x,0)--(\x,2.1);
 \fill (\x,2.1) circle (1.65pt);
}
\foreach \x in {3.5,4.3,5.45,5.95,6.55,7.3,8.05,9.65}{
 \draw[rust,fill=white,line width=.9pt] (\x,2.1) circle (2.1pt);
}
\foreach \x in {.7,2.1}
 \draw[teal,->,line width=.85pt] (\x-.33,1.08)--(\x+.41,1.08);
\draw[teal,->,line width=.85pt] (12.07,1.88)--(11.04,1.88);
\fill[ink!11] (5.75,.47) rectangle (11.85,1.63);
\foreach \x in {8.5,10.6} \draw[black!47,densely dotted] (\x,.47)--(\x,1.63);
\draw[ink,line width=.8pt] (5.75,.47) rectangle (11.85,1.63);
\draw[rust,dashed,thick] (6.55,0)--(6.55,2.1);
\node[ink] at (7.52,1.08) {\(Q_c\)};
\draw[ink,thick] (5.75,.17)--(6.55,.17);
\draw[ink] (5.75,.07)--(5.75,.27) (6.55,.07)--(6.55,.27);
\node[anchor=south,inner sep=1.7pt,rust] at (6.55,2.37) {\(z\)};
\node[anchor=south,inner sep=1.7pt] at (8.5,2.37) {\(p\)};
\foreach \p/\i in {.7/1,2.1/2,3.95/3,6.8/4,9.55/5,11.55/6}
  \node[anchor=north] at (\p,-.04) {\(S_{\i}\)};
\end{tikzpicture}
\caption{An ordinary node, drawn with two wall strips allowed at each end. Filled dots mark earlier black coordinates, hollow dots red ones. Arrows in the shaded strips point to the protected walls. The first black mark inherited by \(c\) is \(p\). In the strip before \(p\), the child spans the interval from the median \(z\) to \(p\), so a new mark on that end lies in the short interval indicated below \(Q_c\).}
\label{fig:median}
\end{figure}

Rule~1 applies to a prefix of the strips and rule~2 to a suffix, even with the stated priority. Suppose a cut of rule~1 enters a child \(c\). The right endpoint of \(Q_c\) must lie strictly inside that strip \(S_i\), since otherwise the fragment would touch the protected right wall. All strips farther left also use rule~1, and every other fragment of \(c\) in them touches the protected wall. Thus only \(S_i\) sends new cuts through \(c\). Its open projection contains at most \(i-1<b\) inherited black marks and no red marks. The argument for rule~2 is symmetric. In either case add the new vertical coordinates in red. Lemma~\ref{lem:wall} gives at most \(2k\) of them and at most two new horizontal coordinates.

If neither wall rule sends a new cut through \(c\), only the balanced rule can do so. Add its vertical coordinates in black. Only the two endpoint strips can contribute, giving at most two median cuts and \(2h\) further abscissas, hence at most \(b\) new marks. No horizontal cut enters \(c\) in this case.

\paragraph{A line node.}
Take a median \(t\) of the height list, counting multiplicities. Apply Lemma~\ref{lem:line} to \(L=\{y=t\}\) and the remaining row in the whole box, without first cutting at the black marks. Add all new vertical coordinates in black. Children crossed by \(L\) receive no cuts from any plan. Each other child inherits at most half the list, since its open height interval is on one side of \(t\). It receives at most \(b\) new black marks and at most six new entries in its height list.

\paragraph{The first two bounds.}
For (\ref{inv:heights}), a child of an ordinary node has at most \(14+2=16\) entries. At a line node a protected child inherits at most the old list, and each other child has at most \(16/2+6=14\) entries. Induction gives \(m(v)\le16\).

Every line node also has fewer than \(b\) black marks. A transition from an ordinary node to a line node requires a horizontal cut, hence a wall rule. As long as the list length stays above \(14\), the next child must be protected, so no new cuts enter it. For (\ref{inv:red}), only a wall rule adds red marks, and then the child inherits no old red marks. The new ones come from a single plan and number at most \(2k\).

\subsubsection{Bounding the number of black marks}\label{sec:colormarks}

For an integer \(j\ge0\) put \(\digits(j)=\ceil{\log_2(j+1)}\), the number of binary digits of \(j\), with \(\digits(0)=0\). For a nonempty set \(X\) of black marks let \(\ell(X)\) and \(r(X)\) count the red marks strictly to the left and strictly to the right of all of \(X\), respectively. We claim that at every node
\begin{equation}\label{eq:block}
    |X|+b\,\digits(\ell(X))+b\,\digits(r(X))\le 2b(h+1)
                   \quad\text{for every such }X.
\end{equation}
Taking \(X\) to be the full set of black marks when nonempty gives (\ref{inv:black}). The coefficient \(b\) allows \(b\) new black marks at one end when the red count there loses a binary digit.

\begin{proof}[Proof of the claim]
As \(\digits(2k)=h\), the inequality is automatic for \(|X|\le2b\).
This handles the roots and every child receiving a new cut from a wall
rule. It also handles every child of a node with \(m(v)>14\), since the
parent has fewer than \(b\) black marks and adds at most \(b\). Restriction
alone preserves the inequality.

Consider the balanced searches at an ordinary node. Fix \(X\) in the
child with \(|X|>2b\). Let \(Y\) be the inherited marks in \(X\). This set
is nonempty because there are at most \(b\) new marks. Every strip
between two inherited black marks is spanned by the child and sends
no new cuts through it. Thus every new mark lies outside the span of \emph{all} the inherited black marks, including those omitted from \(Y\).

We compare \(X\) with \(Y\) in the parent, possibly enlarging \(Y\) at either end. If \(X\) contains no new mark on the left, its leftmost mark is unchanged and the number of red marks before it can only decrease. Otherwise let \(x=\min X\). The first inherited black mark \(p\) of the child is to the right of \(x\), and \(x\) lies in the strip immediately before \(p\). Let \(\sigma\) count the parent's red marks to the left of \(p\).

If \(\sigma>0\), then \(\ell(X)\le\floor{\sigma/2}\). Only this last strip can contribute red marks to the left of \(x\) in the child. If it has none, \(\ell(X)=0\). Otherwise let \(z\) be their lower median. When the child begins at or to the right of \(z\), only the right half can remain. When it begins to the left of \(z\), it spans the strip from \(z\) to \(p\), so no cut strictly between \(z\) and \(p\) enters it (Figure~\ref{fig:median}). Thus \(x\le z\), and only the left half can precede \(x\). In the parent at least \(\sigma\) red marks precede \(Y\). Since \(\digits(\floor{\sigma/2})=\digits(\sigma)-1\), the decrease in the left term is at least the number of new marks of \(X\) on the left.

If \(\sigma=0\), the balanced rule was used despite the absence of red marks in this strip and to its left. The strip must therefore be past the first \(b\) strips. At least \(b\) black marks of the parent precede the strip and lie outside the child's open projection. Add them to \(Y\) in the parent. This accounts for the at most \(b\) new marks on this end, where the child's red count is zero.

Apply the same argument on the right. Any additions to \(Y\) on one end
do not change the other end because \(Y\) is nonempty. Thus the left
side of~\eqref{eq:block} for \(X\) in the child is bounded by that for
the resulting set in the parent. This proves the claim by induction.
\end{proof}

\subsubsection{Assigning colors}

By (\ref{inv:black}) at most \(2b(h+1)\) members of a row are exceptional at black marks and at most \(2b(h+1)+1\) more at median cuts, one per strip. Consider any remaining member. Every earlier vertical cut that could enter it has its coordinate among the marks at this node, since a coordinate inside the member's open projection persists by containment. A black mark there would have made the member exceptional. Thus by (\ref{inv:red}) all such cuts come from at most one earlier plan. Every earlier horizontal cut that could enter the member has an entry in the height list, whose length is at most sixteen by (\ref{inv:heights}).

Give the plans at a node distinct colors, working from the roots down. Avoid the colors of the plans in the height list and the color of the plan responsible for the red marks, if present. Of twenty colors at most seventeen are forbidden, leaving at least three. Give each remaining row member the color of its assigned plan.

For each color use the plan of that color wherever it occurs and the default plan elsewhere. Restrict to fragments as in Section~\ref{sec:colortree}. No member of this color is cut before reaching its own plan, which isolates it.\hfill\(\square\)

\subsection{Completing the coloring}

\begin{lemma}\label{lem:singleton}
If a row forest has at most one member in each row, its members can be colored with \(25\) colors so that each color class is guillotine separable.
\end{lemma}
\begin{proof}
At a node with one member \(A\) we can isolate \(A\) while protecting
every child crossed by any prescribed axis-parallel line. To see this
for a vertical line, note that the protected children have disjoint
open height intervals. Among those overlapping \(A\) horizontally,
remove the ones above \(A\) in one horizontal batch and the ones below
in another, exactly as in Lemma~\ref{lem:wall}. The cuts miss the other
protected interiors. The remaining protected children are horizontally disjoint from \(A\), so cuts at its vertical sides and then its horizontal sides isolate it without entering a protected child. Finish with the default plan in the other pieces. There are at most six cuts besides the default completions. Exchange the axes for a horizontal line. At an empty row use the default plan.

Keep a list of earlier cut coordinates on each axis, with a separate entry for each plan using a coordinate. Let \(m'\) be the combined length of the lists. Choose a median of the longer list and protect the children crossed by the corresponding line. When both lists are empty, use any line. A protected child only inherits entries. Any other child inherits at most half the longer list, so its combined length is at most \(3m'/4+6\). Starting with empty lists gives \(m'\le24\) everywhere. At each node avoid the colors of the plans in its lists. With \(25\) colors one is always available. As before, the plans of one color separate their chosen members together.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:color}]
By Lemma~\ref{lem:tree} there are at most four row forests. Use a separate set of colors for each. Apply Lemma~\ref{lem:round} and leave only the exceptional members in their original rows. The child boxes and their default plans are unchanged. Begin the next round with no marks and empty height lists, using fresh colors. The new bound on the row size is
\[
 f(k)=4b(k)(h(k)+1)+1=O\bigl(\log^2(k+2)\bigr).
\]
For all sufficiently large \(k\), \(f(f(k))\le\log_2 k\), since \(f(f(k))=O((\log\log k)^2)\). Each row starts with at most \(s\) members, so \(O(1+\ls s)\) rounds reduce the maximum row size to an absolute constant \(K\). Number the remaining members of each row consecutively starting at \(1\). For each \(i\le K\), the members numbered \(i\), with the same boxes, form a row forest with at most one member per row. Apply Lemma~\ref{lem:singleton} to each index, using at most \(25K\) further colors per forest.

Apply the coloring to an optimal packing of \(s\) rectangles. Each class has weight at most \(\gopt\), so \(\OPT\le O(1+\ls s)\,\gopt\). Since \(s\le n\), this proves the upper bound.

For each \(n\ge1\), Gajjala, Raman and Ray~\cite[Theorem~12]{grr} constructed a packing of \(n\) rectangles with no guillotine-separable subfamily larger than \(O(n/(1+\ls n))\). With unit weights this gives \(\OPT=n\) and \(\gopt=O(n/(1+\ls n))\). The same bound on the size of each color class forces \(\Omega(1+\ls n)\) colors.
\end{proof}

\section{Further questions}\label{sec:end}

Can a polynomial-time algorithm achieve a ratio strictly below two, even for unit weights? Theorem~\ref{thm:color} rules out a constant factor for algorithms that always return a guillotine-separable packing. Our algorithm allows a local packing in each box. Could a different local choice reduce the loss from taking the better of the two orders of cuts?

What is the integrality gap of~\eqref{eq:lp}? Theorem~\ref{thm:main} bounds it by an absolute constant. The examples in~\cite{agrr,bal} give a lower bound of \(5/2\) on the supremum.

\paragraph{Boxes in three dimensions.}
The packing and coloring bounds of Part~I fail for axis-parallel boxes in \(\mathbb R^3\). For infinitely many \(n\), Tomon~\cite[Theorem~1.1]{tomon} constructed a triangle-free intersection graph \(G\) of \(n\) such boxes with independence number \(\alpha(G)=O(n\log\log n/\log n)\). Since \(\omega(G)\le2\), giving every box value \(1/2\) is feasible in the analogue of~\eqref{eq:lp}. For unit weights this gives \(\LP/\OPT\ge n/(2\alpha(G))\). Also, \(\chi_f(G)\ge n/\alpha(G)\), since each independent set covers at most \(\alpha(G)\) vertices. Thus both \(\LP/\OPT\) and \(\chi_f(G)/\omega(G)\) are \(\Omega(\log n/\log\log n)\) on these examples. Since \(\chi(G)\ge\chi_f(G)\), this also rules out a linear bound for ordinary coloring.

\paragraph{Formal verification.}
We verified the existence of an \(O(\omega)\)-coloring, the \href{https://github.com/rishigajjala/weighted-misr-lean/blob/8bae6e56e2a377efef8d37adb7ab24d487b815b8/VERIFICATION.md}{guillotine bounds} and the weight guarantees of both packing algorithms in Lean~4. The new coloring algorithm, the running-time analyses and the LP solver are outside the formalization.

\paragraph{Acknowledgment.}
OpenAI's ChatGPT and Codex were used to develop the proofs and prepare the manuscript.


\end{document}